\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm,top=24mm,bottom=25mm,headheight=15pt]{geometry}
\usepackage{array,titlesec,amsmath,amsthm,amssymb,booktabs,microtype,fancyhdr,xcolor}
\definecolor{ink}{HTML}{142B40}
\definecolor{sea}{HTML}{165575}
\usepackage[colorlinks,linkcolor=sea,urlcolor=sea,citecolor=sea,pdftitle={Optimal Copy Dependence for Quantum Money with a Classical Oracle},pdfauthor={Liheng Ji},pdfsubject={Preprint, 18 December 2026},pdfkeywords={quantum money, quantum query complexity, no-cloning, classical oracles},bookmarksopen=false]{hyperref}
\titleformat{\section}{\large\sffamily\bfseries\color{ink}}{\thesection}{.7em}{}
\titleformat{\subsection}{\normalsize\sffamily\bfseries\color{sea}}{\thesubsection}{.7em}{}
\titlespacing*{\section}{0pt}{10pt}{5pt}
\titlespacing*{\subsection}{0pt}{8pt}{3pt}
\newtheorem{thm}{Theorem}
\newtheorem{lemma}[thm]{Lemma}
\newtheorem{prop}[thm]{Proposition}
\newtheorem{cor}{Corollary}
\newtheorem{mainthm}{Theorem}

\newcommand{\ket}[1]{\lvert #1\rangle}
\newcommand{\bra}[1]{\langle #1\rvert}
\newcommand{\ip}[2]{\langle #1,#2\rangle}
\newcommand{\norm}[1]{\lVert #1\rVert}
\newcommand{\E}{\mathbb E}
\newcommand{\C}{\mathbb C}
\newcommand{\F}{\mathbb F}
\newcommand{\Tr}{\operatorname{Tr}}

\newcommand{\id}{\mathrm{id}}
\newcommand{\op}{\mathrm{op}}

\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv #1}}

\newcommand{\Adv}{\mathcal A}
\title{Optimal Copy Dependence for Quantum Money with a Classical Oracle}
\author{Liheng Ji}
\date{18 December 2026}

\makeatletter
\newcommand{\preprinttitle}{%
  \begingroup
  \renewcommand{\thefootnote}{\ensuremath{*}}%
  \begin{center}
    {\LARGE\bfseries Optimal Copy Dependence for Quantum Money\\[3pt]
     with a Classical Oracle\par}
    \vspace{8pt}
    {\normalsize \@author\footnotemark\par}
    \vspace{2pt}
    {\small \@date\par}
  \end{center}
  \footnotetext{Tsinghua University. \href{mailto:jlh23@mails.tsinghua.edu.cn}{\texttt{jlh23@mails.tsinghua.edu.cn}}}%
  \endgroup
}
\makeatother

\begin{document}
\thispagestyle{plain}
\preprinttitle

\begin{abstract}
How much do $c$ identical banknotes help their holder produce one more? We determine the optimal query security of pure $n$-qubit notes with public verification using a classical Boolean oracle. Fix a constant verification budget $v\ge18$ and require only that an honest note passes with mean probability at least $a\ge1/2$. Over all such schemes, the infimum of the optimal mean probability that $c+1$ outputs jointly pass after $T$ queries is
\[
                 \Theta_v\!\left(a^{c+1}\min\{1,(c+1)(T+1)^2/2^n\}\right).
\]
If the $r$th largest eigenvalue of the verification effect must be at least $1/4$, the factor $c+1$ inside the minimum becomes $c+r$. We prove the universal bound by filtering the environment of a universal cloner and accounting for the input left after each failed attempt. No spectral gap is required. Our matching construction for perfect completeness uses an exponential classical table and verifies exactly in eighteen queries. Its proof compares matchings with prescribed counts to compressed permutations and tracks phase multiplicities on forests. On a fixed phase ensemble, conjugate access reduces the query cost by a factor asymptotic to $\sqrt{c+1}$ for $c=o(2^n)$ and fixed target success. For polynomially many copies stored using a public code that recovers a full logical space, the optimal query exponent is half the memoryless channel's quantum capacity.
\end{abstract}

\section{Introduction}\label{sec:model}

Suppose a bank issues $c$ identical copies of a pure state. A holder must return $c+1$ notes that all pass verification. Can using the originals during the computation help more than putting them aside and trying to prepare a fresh note?

First fix the notes and vary only what the holder can query. Write $[m]=\{0,\ldots,m-1\}$, $N=2^n$ with $n\ge1$, and $p=c+1$. For a public prime $512N<q<1024N$, draw $s_x$ independently and uniformly from $\mathbb F_q$. Our note is
\begin{equation}\label{eq:note}
     \ket{\psi_s}=\frac1{\sqrt N}\sum_{x\in[N]}\zeta^{s_x}\ket x,
                  \qquad \zeta=e^{2\pi \mathrm i/q}.
\end{equation}
Write $R_s=I-2\ket{\psi_s}\bra{\psi_s}$. A controlled $R_s$ lets the holder test the note. A public implementation using a classical oracle gives a second operation. Every oracle gate is real, so conjugating the known gates also makes $\overline R_s$ available~\cite{zmodel}. The holder can furthermore call the underlying table on inputs of their choice.

\begin{center}
\small
\begin{tabular}{@{}lcl@{}}
\toprule
Access to the note in \eqref{eq:note} & Queries for success $\gamma$ & One query\\
\midrule
Direct reflection $R_s$ & $(a_\gamma+o(1))\sqrt N$ & Controlled reflection\\[3pt]
Choice of $R_s$ or $\overline R_s$ & $(a_\gamma+o(1))\sqrt{N/p}$ & Controlled reflection\\[3pt]
Entire verification table & $\Theta_\gamma(\sqrt{N/p})$ & Boolean query\\
\bottomrule
\end{tabular}
\par\smallskip
\parbox{.96\linewidth}{\footnotesize All three rows use the same phase ensemble, $p=o(N)$ and fixed mean success $0<\gamma\le1$, with $a_\gamma=\frac12\arcsin\sqrt\gamma$. The direct-reflection order follows from Hao et al.~\cite{hao}. Corollary~\ref{cor:interfaces} proves the comparison, including the leading constants for both reflection models.}
\end{center}

For example, with $c=\lfloor N^{1/3}\rfloor$, the first interface requires $\Theta(N^{1/2})$ calls. Conjugate access reduces the cost to $\Theta(N^{1/3})$. Our main construction shows that one can expose every address of a classical table implementing the test while keeping this last cost at $\Theta(N^{1/3})$.

\subsection{Model and main results}

Let $\mathcal H=\C^N$. A note at a fixed public key and serial is a pure ray $\ket\psi$. Put $P_\psi=\ket\psi\bra\psi$. An exact test has acceptance effect $P_\psi$ and a public coherent circuit. All hidden data used by that circuit enter through coherent queries to classical functions or through public classical data. The public key, serial, gates and their descriptions can be used in making other circuits. There is no hidden quantum verification token. A query to a Boolean function $f$ acts by
$\ket{a,b}\mapsto\ket{a,b\oplus f(a)}$. This gate is a real permutation matrix. Known unitaries, including exact rotations, are free. We count every underlying query, including calls inside verification. A strategy may use arbitrary private workspace and adapt its computation to the public data and earlier answers.

For integers $c,T\ge0$, the holder receives $c$ identical copies and may use at most $T$ queries on any execution. Success means that all $p=c+1$ outputs pass. The output state $\rho$ may be entangled, and its joint acceptance probability is $\Tr(P_\psi^{\otimes p}\rho)$. We fix the strategy before sampling the hidden instance. Apart from the public data and the supplied copies, all initial advice and workspace are independent of that instance. Write
\[
             B_N(c,T)=\min\{1,p(T+1)^2/N\},\qquad
             \alpha=\frac{p}{N+c},\qquad \theta=\arcsin\sqrt\alpha.
\]

\begin{thm}[Universal limit]\label{th:limit}
Fix an exact public verifier using $v\ge1$ Boolean queries. For every $c,T$ there is a strategy depending only on these parameters and the public data that succeeds with probability $\Omega(B_N(c,\lfloor T/v\rfloor))$ on every consistent hidden instance. Perfect production of $p$ copies costs $O(v\sqrt{(N+c)/p})$ queries. The strategy needs no advice about the amplitudes of the note.
\end{thm}

\begin{thm}[Matching construction]\label{th:main}
There exists a distribution of classical Boolean functions with $O(n)$ input bits, each associated with a note distributed as in \eqref{eq:note} and a common public verifier using at most $18$ Boolean queries, with the following properties. The successful Kraus operator is $P_\psi$ on every instance. For every $c,T\ge0$,
\begin{equation}\label{eq:bound}
      \sup_{\Adv:\,\le T\ {\rm queries}}
       \E\,\Tr\!\left(P_\psi^{\otimes p}\rho_{\Adv}\right)
                      =\Theta(B_N(c,T)).
\end{equation}
More precisely, the optimum $P_{\rm opt}$ in \eqref{eq:bound} satisfies
\begin{equation}\label{eq:concrete}
       \frac{B_N(c,T)}{648\pi^2}\le P_{\rm opt}
             \le\min\{1,512\,p(T+1)^2/N\}.
\end{equation}
The parity encoding of $\Theta(N^{5/2})$ words of $O(n)$ bits has $6n+O(1)$ Boolean input bits. The same distribution works for all copy counts and budgets. Section~\ref{sec:bank} extends the construction to short classical keys and adaptive issuance.
\end{thm}

\paragraph{Optimizing over public verifiers.}
Fix an integer $v\ge18$ independent of $n$. Let $\mathfrak S_{n,v}$ consist of setup distributions for the single-serial model above, each with a public verifier of cost at most $v$. Write $P_{\mathcal S}(c,T)$ for the supremum of mean success for $\mathcal S$. The strategy may depend on $\mathcal S$ and use all public data. Theorems~\ref{th:limit} and~\ref{th:main} give
\begin{equation}\label{eq:minimax}
 \frac{B_N(c,T)}{2\pi^2v^2}
 \ \le\ \inf_{\mathcal S\in\mathfrak S_{n,v}}P_{\mathcal S}(c,T)
 \ \le\ \min\{1,512 B_N(c,T)\}.
\end{equation}
The left inequality holds for every $v\ge1$ by the calculation in Section~\ref{sec:limit}. The construction on the right uses one distribution for all $c,T$. Its classical words take exponential space in $n$. We charge for oracle queries only.

\paragraph{How much can a more general verifier gain?}
Allow any public verifier with acceptance effect $0\le F\le I$. The $p$ final tests use fresh work registers and independent randomness, so the joint effect is $F^{\otimes p}$. The $c$ inputs are still identical copies of a pure state $\psi$. Write $h=\bra\psi F\ket\psi$ and let $r_F$ count the eigenvalues of $F$ at least $1/4$, with multiplicity. We impose no restriction on the remaining spectrum.

\begin{mainthm}[General public verification]\label{main:general}
Fix a constant integer $v\ge18$, a completeness floor $1/2\le a\le1$ and $1\le r\le N$. Among schemes with at most $v$ Boolean queries per verification and $\E_{\rm setup} h\ge a$, require also $r_F\ge r$ on every instance if $r>1$. When $r=1$ there is no spectral promise. For all $c,T\ge0$,
\begin{equation}\label{eq:general}
 \inf_{\mathcal S}\ \sup_{\Adv:\,\le T\ {\rm queries}}
       \E_{\rm setup}\Tr(F^{\otimes p}\rho_{\Adv})
     =\Theta_v\!\left(a^p\min\{1,(r+c)(T+1)^2/N\}\right).
\end{equation}
The constants are uniform in $n,a,r,c,T$. One distribution for each $n,a,r$ attains the upper bound simultaneously for all $c,T$.
\end{mainthm}

For $r=1$ and $a^p$ bounded away from zero, this is the exact-verification order in \eqref{eq:minimax}. Thus \emph{mean completeness alone} suffices for the same limitation on security. The factor $a^p$ accounts for the option of independently rejecting each note with probability $1-a$. A verifier that accepts many directions with substantial probability is subject to a stronger limitation. For example, under a fixed rate of independent depolarization, acceptance of the noisy note with probability at least one half forces $r_F$ to grow exponentially in $n$ (Corollary~\ref{cor:depol}). The proof of Theorem~\ref{main:general} is in Section~\ref{sec:general}.

\paragraph{Storage noise and public codes.}
How does a public code for a memoryless channel $\mathcal N$ affect security when it protects the entire logical space? For polynomially many copies the optimal exponential rate of the query budget is $Q(\mathcal N)/2$, where $Q$ denotes quantum capacity. More generally, if $p=2^{bn+o(n)}$ the rate is $\max\{Q(\mathcal N)-b,0\}/2$ for every fixed target in $(0,1)$. Theorem~\ref{main:capacity} proves this for public codes under storage noise and ideal verification operations. A verifier that accepts noisy notes need not recover an entire logical space.

\paragraph{Further results.}
For complex Haar states, Theorem~\ref{th:haar} gives the exact success curve for the two reflections, both in Haar mean and in the worst case. For the table construction, Theorem~\ref{th:public} allows $k$ adaptive requests interleaved with public queries. Under a cap of $b$ requests per serial, the factor $c+1$ becomes $1+\min\{b,k\}$, with all $k+1$ outputs tested. Theorem~\ref{th:entropy} gives a tight $\Theta(N)$ bound on the number of hidden random bits needed for a single serial in the nonuniform model.

\subsection{Technical overview}\label{sec:overview}

\paragraph{Amplifying the universal cloner.}
Werner's universal cloner~\cite{werner} produces $p$ outputs of joint fidelity $p/(N+c)$. To amplify this probability we need two reflections. Reflecting about the initial $c$ copies would require knowledge of the note. We retain the environment in the cloning isometry $V$ of Brzi\'c et al.~\cite{bgsq}. Testing this last register against $\overline\psi$ projects the outputs onto the desired copies. Projecting the joint target back onto the \emph{entire image} of $V$ gives a multiple of the starting vector. The reflection about that image is known, and the public verification circuit implements the conjugate test. Together they rotate a two-dimensional plane through a known angle.

How much can the two reflections achieve? Regard the algorithm's amplitudes as functions of the note. For a Haar state the initial amplitudes are homogeneous holomorphic polynomials of degree $c$. For \eqref{eq:note} they are Fourier characters indexed by histograms of mass $c$. In both cases we compress the verification projectors to the initial subspace, compute how far a query can rotate a state away from it, and bound the final angle to the accepting space. The two ensembles give different finite-dimensional calculations. The Haar calculation gives equality, while the phase calculation determines the leading query costs in the first two rows of our comparison.

\paragraph{When verification is imperfect.}
The environment need no longer identify the desired extra copy. There may be many eigenvalues near any proposed cutoff. We interleave increasingly accurate spectral tests with amplification~\cite{hmw}. Each step reflects about the image of the whole symmetric input space. After a failed attempt, reversing the circuit and projecting back onto that space reweights the unknown input. We compute this reweighting exactly in an eigenbasis used only in the proof. On each occupation vector either the useful flags already have substantial total weight or the next attempt nearly triples their amplitudes. Weighting the resulting bound by the probability that the original copies pass gives the factor $r_F+c$ in the universal bound.

\paragraph{Exact verification by counting paths.}
For each logical index $x$ make $K=\Theta(\sqrt N)$ positions. A hidden permutation maps the $M=NK$ positions to rows. A forward lookup $F$ returns a row, an independent tag and a masked phase. A conditional lookup $C$ at that row with the correct tag erases the position and the phase field. We Fourier transform the tag, so a row needs only $\Theta(N)$ frequencies. Each row-frequency pair is a port.

A third lookup $G$ pairs ports and supplies a phase difference. After reversing the preparation, every path from $x$ to $x'$ contributes the same phase $\zeta^{s_{x'}-s_x}$. Sampling the matching with equal counts for all ordered pairs, including the diagonal, makes this block a known multiple of $\ket{\psi_s}\bra{\psi_s}$. Three coherent traversals after attenuation give the exact accepting operator.

\paragraph{What direct access to the table changes.}
For a direct reflection, Hao et al.~\cite[Sections~4.1--4.3]{hao} record the multiplicities of phase indices in the Fourier basis. The $c$ initial copies contribute a histogram of mass $c$. Joint acceptance subtracts a histogram of mass $c+1$. If the starting histogram is nonnegative, the difference has a negative coordinate. Every ordered output tuple producing the same difference must contain that coordinate, which limits the fraction of such tuples to $p/N$.

In our table, $F$ can transfer a phase frequency to a row mask, and $G$ can move it between rows. To recover the missing counts we use the graph of recorded matching edges. In each tree, the sum of mask frequencies is its charge. For every nonzero charge we choose one root and add the charge back at that root's logical label. We require the resulting vector to be a histogram of mass $c$. Different root choices may occur in superposition. Neighboring choices can share a direction, which we assign to one endpoint according to a fixed order. This gives orthogonal root spaces but disturbs the logical labels. We control this disturbance on the coefficients before projecting the roots.

\paragraph{From the actual table to joint acceptance.}
The proof of the upper bound proceeds in four steps.

\begin{enumerate}
\setlength{\itemsep}{2pt}\setlength{\parsep}{0pt}\setlength{\topsep}{3pt}
\item \emph{Compare matchings with the row permutation fixed.}
The prescribed counts correlate the matching with the rows. We generate the matching by shuffling each group independently into an array of slots. To compare the compressed shuffles to an unrestricted compressed matching, we assign each stored edge to a compatible slot in superposition. At each assigned slot we remove the direction in which both endpoints are uniform. This keeps the cases in which only one endpoint is recorded. The resulting map has a kernel. Lemma~\ref{lem:balance} uses its contractivity in one direction to bound the square root of success.

\item \emph{Average over the rows and compress their permutation.}
Once the first comparison map has disappeared from the bound, we average over the row permutation and apply the indexed state estimate of Carolan and Majenz~\cite{cm}. The two comparisons cost $O(T/\sqrt N)$ in the range of interest. We then expand each middle parity operation exactly into two modular calls. A separate private register that spans different lookups stays in the experiment until the final test (Section~\ref{sec:schedule}).

\item \emph{Bound the effect of one query.}
At fixed matching record and mask frequencies, the forest determines a map from root coefficients to physical states. We compare a whole forward query to a unitary on the coefficient space. Changing the priority of one row handles conditional access. For a matching lookup we bound a commutator using addition and deletion of a leaf. Each public query contributes $O(\sqrt{p/N})$ in norm outside the good subspace. The size bounds come from the actual compressed state before the query (Sections~\ref{sec:good}--\ref{sec:transitions}).

\item \emph{Count accepted outputs.}
Fix the root choices and their logical labels before projection. The corrected histogram now allows the negative-coordinate argument. The map taking coefficients to physical states is independent of the phase histogram, so we can apply the joint test before this map. Its contractivity controls the sum over the remaining labels (Lemma~\ref{lem:terminal}).
\end{enumerate}

\subsection{Related work}

\paragraph{Identical notes and public verification.}
Mosca and Stebila~\cite{ms} proposed quantum coins, for which all coins of one denomination are identical. Aaronson~\cite{aar} studied complexity-theoretic no-cloning with a quantum oracle. Aaronson and Christiano~\cite[Theorems~25--27]{ac} constructed public-key quantum money relative to a classical oracle. Their hidden-subspace membership problem requires $\Omega(N^{1/4})$ queries for constant success given one copy. Ananth and Goldin~\cite{ag} and \c{C}akan et al.~\cite{cgkny} obtain security with many identical copies under computational assumptions. We ask for a quantitative bound in $n,c,T$ against a computationally unbounded holder.

\paragraph{Conjugate access.}
Zhandry~\cite[proof of Theorem~35]{zmodel} observes that conjugating the known gates of a circuit preserves its classical oracle queries. Tang, Wright and Zhandry~\cite{twz} show separations for conjugate access in reality testing and commitments. We use the conjugate test on the environment of a cloning isometry~\cite{werner,bgsq}. Our comparison with a full table concerns a single task, producing one additional accepted note. It makes no indifferentiability claim. Qian and Zhandry~\cite[Theorem~6.7]{qz} rule out query security for reusably correct public-key money whose verifier makes only classical queries. Our verifier queries a classical function coherently.

\paragraph{Direct reflection and phase states.}
Hao et al.~\cite[Theorems~4.1 and~4.6]{hao} bound joint success by $(2T+\sqrt{c+1})^2/N$ for the direct reflection on random phase states and the controlled direct reflection on Haar states. They also treat several additional copies. Their phase-state oracle reflects about the state encoded by a random function. It does not reveal that function's values. We refine the one-extra-copy reflection bounds by adding angles and analyze an implementation whose underlying table can be queried directly. For perfect production with direct access and $c=o(N)$, the leading constant agrees with that of quantum search~\cite{zalka}.

\paragraph{Amplification and noise.}
H{\o}yer, Mosca and de Wolf~\cite{hmw} interleave error reduction and amplification for search with bounded-error inputs. Marriott and Watrous~\cite{mw} and Nagaj, Wocjan and Zhang~\cite{nwz} amplify quantum verification while using a single witness. We adapt these ideas to an unknown symmetric input that must also supply the outputs. In particular we account for the disturbance from unsuccessful trials and allow arbitrary intermediate eigenvalues. Yuen~\cite{yuen} constructs noise-tolerant money. We give a necessary condition for accepting depolarized notes and analyze the separate public coding approach discussed in Section~3.3.2 of that work.

\paragraph{Graph tests and compressed records.}
Quantum money from knots~\cite{knots} and component mixers~\cite{lut} motivate testing states by classical transitions. Grewal, Mutreja and Tomer~\cite{gmt} use signed graph constraints and compressed records for a classical oracle separation between QMA and QMA(2). Our proof builds on Zhandry's compressed oracles~\cite{zha}, Carolan's permutation formulation~\cite{car} and the isometric comparison of Carolan and Majenz~\cite{cm}. The additional comparison in Lemma~\ref{lem:balance} handles the prescribed counts needed for exact verification.

\paragraph{Organization.}
Sections~\ref{sec:limit}--\ref{sec:haar} prove the reflection bounds. Section~\ref{sec:construction} gives the construction. Sections~\ref{sec:records}--\ref{sec:reduction} compare experiments, and Sections~\ref{sec:good}--\ref{sec:terminal} prove security. Section~\ref{sec:general} proves Theorems~\ref{main:general} and~\ref{main:capacity}. Section~\ref{sec:bank} treats issuance. Appendices~\ref{sec:entropy}--\ref{sec:angles} cover the size bounds and two local calculations.

\section{Conjugating a verifier and amplifying the universal cloner}\label{sec:limit}

\subsection{What a classical implementation reveals}

Suppose $U$ is the purified verifier, $E$ appends its clean workspace, and $Q$ is the computational acceptance projector, so $E^\dagger U^\dagger Q U E=P_\psi$. We use the observation of Zhandry~\cite[proof of Theorem~35]{zmodel} that each classical query matrix equals its entrywise conjugate. Replacing the known gates by their entrywise conjugates \emph{in the same order} implements $\overline U$ with the same query cost. It has effect $P_{\overline\psi}$. This operation never takes an unknown quantum input to its conjugate.

For a projective effect, $U^\dagger Q U E=E P_\psi$. Indeed the squared norm of the difference on an arbitrary input is the quadratic form of $P_\psi-P_\psi^2$. Thus a coherent phase on acceptance and uncomputation give a reflection about the note with clean workspace, and conjugating gives the reflection about its conjugate. For a controlled version one may simply control the phase between the two calls to the circuit. Thus one controlled reflection costs at most $2v$ Boolean queries.

\subsection{The isometry and its two-dimensional plane}

Use $\mathcal S_j=\operatorname{Sym}^j(\mathcal H)$ with $\mathcal S_0=\C$. In the normalized occupation basis write
$a_i\ket{\mathbf m}=\sqrt{m_i}\ket{\mathbf m-\mathbf e_i}$, zero for $m_i=0$, and let $a_i^\dagger$ be the adjoint. We use the one-extra-copy case of the dilation of Brzi\'c, Grinko, Studzi\'nski and Quintino~\cite[Theorem~2, Eq.~(11)]{bgsq}. In occupation coordinates the isometry is
\begin{equation}\label{eq:cloner}
 V:\mathcal S_c\longrightarrow\mathcal S_p\otimes\mathcal H,\qquad
 V=\frac1{\sqrt{N+c}}\sum_{i=0}^{N-1}a_i^\dagger\otimes\ket i .
\end{equation}
It is isometric since $\sum_i a_i a_i^\dagger=(N+c)I$ on $\mathcal S_c$. Discarding the last register gives the symmetric universal cloner of Werner \cite{werner}. To see the identification, if $S_p$ is the symmetric projector, then $a_i^\dagger\ket\phi=\sqrt p\,S_p(\ket\phi\otimes\ket i)$ for $\ket\phi\in\mathcal S_c$. The reduced channel is $\alpha S_p(\rho\otimes I)S_p$. The public circuit lets us test the environment coherently.

Let $\ket{\psi^j}=\ket\psi^{\otimes j}$, $\ket w=V\ket{\psi^c}$, $\ket g=\ket{\psi^p}\ket{\overline\psi}$ and $Q_*=I\otimes P_{\overline\psi}$. The multinomial expansion gives $a_i\ket{\psi^p}=\sqrt p\,\psi_i\ket{\psi^c}$. Consequently
\begin{equation}\label{eq:plane}
       Q_*\ket w=\sqrt\alpha\ket g,\qquad
       V^\dagger\ket g=\sqrt\alpha\ket{\psi^c},\qquad
       VV^\dagger\ket g=\sqrt\alpha\ket w .
\end{equation}
In the first identity the coefficient of $a_i^\dagger$ is $\psi_i$ because the bra is $\bra{\overline\psi}$. In the second identity the two factors give $\sum_i|\psi_i|^2$. In particular, the reflection about the entire known image of $V$ acts on this plane as the reflection about $\ket w$. No reflection about the $c$ unknown input copies is being assumed.

\begin{proof}[Proof of Theorem~\ref{th:limit}]
The product $(2VV^\dagger-I)(I-2Q_*)$ rotates the plane in \eqref{eq:plane} by $2\theta$. Starting in $\ket w$, after $j$ iterations the squared overlap with $\ket g$ is $\sin^2((2j+1)\theta)$. The joint success on the first $p$ registers is at least that overlap, including for $j=0$.

For exact amplification \cite{bhmt} take
\[
       j_*=\left\lceil\frac{\pi}{4\theta}-\frac12\right\rceil,\qquad
                 \theta_*=\frac{\pi}{4j_*+2}\le\theta .
\]
Append a known qubit $\ket b$ with $\langle1|b\rangle=\sin\theta_*/\sin\theta$. Replace the two projectors by $VV^\dagger\otimes\ket b\bra b$ and $Q_*\otimes\ket1\bra1$. The same identities hold with $\ket w\ket b$, $\ket g\ket1$ and angle $\theta_*$. Exactly $j_*$ controlled conjugate reflections now give the target with certainty.

For a smaller budget take $j=\lfloor T/(2v)\rfloor<j_*$ without attenuation. Since $(2j+1)\theta<\pi/2$, the sine chord bound gives success at least $4(2j+1)^2\alpha/\pi^2$. This is $\Omega(B_N(c,\lfloor T/v\rfloor))$ because $2j+1\ge(\lfloor T/v\rfloor+1)/2$ and $\alpha\ge\frac12\min\{1,p/N\}$. More explicitly, $2j+1\ge(T+1)/(2v)$ gives
\[
 \Pr[\text{all $p$ outputs pass}]
 \ \ge\ \frac{(T+1)^2\alpha}{\pi^2 v^2}
 \ \ge\ \frac{B_N(c,T)}{2\pi^2v^2}.
\]
The last lower bound also holds at saturation, where success is one. This proves the theorem and the lower bound in \eqref{eq:minimax}.
\end{proof}

\paragraph{Stability under a small implementation error.}
If instead the effect $F$ satisfies $\norm{F-P_\psi}_{\op}\le\epsilon$, the clean-input reflection error is at most $2(\sqrt\epsilon+\epsilon)$. Indeed $E^\dagger U^\dagger QU E=F$ and the squared norm of the component of $U^\dagger QU E$ perpendicular to the clean space is $\norm{F-F^2}_{\op}\le\epsilon$ by the eigenvalue perturbation bound. Fresh workspace and telescoping on ideal prefixes suffice. Relative to the ideal projector tests, $j$ iterations change success by $O(j\sqrt\epsilon)$ for $\epsilon\le1$. Testing the outputs with $F^{\otimes p}$ costs at most another $p\epsilon$ in probability. This perturbation estimate can be weak at large budgets. Section~\ref{sec:general} uses a different strategy that requires only completeness.

\subsection{Allowing a larger accepting subspace}

Higher-rank tests occur in noise-tolerant money, for example in the construction of Yuen~\cite[Lemma~3.5]{yuen}. Here we ask only how the rank changes the universal strategy, under the stated support assumption on the input.

\begin{prop}[Projective verification of any rank]\label{prop:rank}
Let the public effect be a projector $P$ of rank $1\le r\le N$. From any normalized input supported in $\operatorname{Sym}^c(\operatorname{ran}P)$ the universal strategy produces $p$ jointly accepted registers with certainty using $O(v\sqrt{(N+c)/(r+c)})$ queries if $r$ is known. If $r$ is unknown, a fixed budget of $t$ conjugate reflections suffices for success $\Omega(\min\{1,(t+1)^2(r+c)/(N+c)\})$. In particular this applies to identical copies of any pure valid note. The goal here is joint acceptance. The outputs may differ from the original ray.
\end{prop}
\begin{proof}
Set $Q=I\otimes\overline P$ and write $d\Gamma(P)=\sum_{ij}P_{ij}a_i^\dagger a_j$, the sum of $P$ on the $c$ input positions. Commuting one annihilation operator through one creation operator gives
\[
 V^\dagger Q V=\frac1{N+c}\sum_{ij}\overline{P_{ij}}a_i a_j^\dagger
              =\frac{rI+d\Gamma(P)}{N+c}.
\]
On the stated inputs this is the scalar $\alpha_r=(r+c)/(N+c)$. For an orthonormal basis $(u_j)_{j=1}^r$ of $\operatorname{ran}P$, the vector $QV\ket\phi$ is $(N+c)^{-1/2}\sum_j a^\dagger(u_j)\ket\phi\ket{\overline{u_j}}$, where $a^\dagger(u)=\sum_i u_i a_i^\dagger$. Its first $p$ positions are all supported in $\operatorname{ran}P$. If $r=N$, all outputs are already accepted at zero cost. For $r<N$ the two-plane identities hold with $\ket w=V\ket\phi$ and $\ket g=Q\ket w/\sqrt{\alpha_r}$. This proves the known-rank assertion by exact amplification, including superpositions. Mixed inputs follow by linearity.

For unknown $r$, with probability one half use zero rounds and otherwise choose $j$ uniformly from $0,\ldots,t$. Put $u=\arcsin\sqrt{\alpha_r}$ and $L=t+1$. For $u\ge\pi/4$ the zero-round branch suffices. For $Lu\le\pi/4$ the sine chord bound and the mean of $(2j+1)^2$ give success $\Omega(L^2\alpha_r)$. In the remaining range $u<\pi/4<Lu$, the mean squared overlap on the uniform branch is
\[
           \frac12-\frac{\sin(4Lu)}{4L\sin(2u)}\ge\frac14 ,
\]
using $\sin(2u)\ge4u/\pi$. This proves the budget guarantee.
\end{proof}

\section{An exact benchmark for complex Haar states}\label{sec:haar}

The next result concerns a separate model. One query selects coherently between $I-2P_\psi$, $I-2P_{\overline\psi}$ and identity. All other data apart from the $c$ supplied copies are independent of $\psi$. The queries reveal no circuit description.

\begin{thm}[Complex Haar states with conjugate access]\label{th:haar}
Let $\psi$ be uniform on the complex unit sphere. The optimal mean success for $c$ inputs, $p=c+1$ joint outputs and $t$ queries in the two-reflection model is exactly
\begin{equation}\label{eq:exact}
       \sin^2\!\left(\min\{\pi/2,(2t+1)\theta\}\right).
\end{equation}
The optimal worst-case success over all complex unit vectors is the same.
\end{thm}
\begin{proof}
Section~\ref{sec:limit} attains the claimed value or better on each state. We bound the mean from above. Work in $L^2$ of the complex unit sphere with normalized Haar measure and vector values in all algorithm registers. An algorithm is a unit vector in this Hilbert space after purification. Let $\Pi$ project its scalar dependence onto the space of homogeneous holomorphic degree-$c$ polynomials, leaving all algorithm registers untouched. The initial vector lies in $\Pi$. All instance-independent operations commute with it.

\textit{Compressing one query.}
Put $d_j=\binom{N+j-1}{j}$. A normalized monomial basis in degree $j$ is
$\sqrt{d_j j!/\prod_i m_i!}\,\psi^{\mathbf m}$ for $\sum_i m_i=j$. This follows from $\int P_\psi^{\otimes j}\,d\psi=S_j/d_j$, by unitary invariance on the symmetric power and trace one. Thus multiplication by $\psi_i$ from degree $c$ to $c+1$ is $M_i=a_i^\dagger/\sqrt{N+c}$. The compression of multiplication by $\overline{\psi_i}\psi_j$ to degree $c$ is $M_i^\dagger M_j$.

For the conjugate projector the compressed block matrix is $[M_i^\dagger M_j]_{ij}$. Its nonzero eigenvalues are $\alpha$, since $\sum_j M_jM_j^\dagger=pI/(N+c)$ on degree $p$. For the direct projector the entries are
\[
       M_j^\dagger M_i
          =\frac{\delta_{ij}I+a_i^\dagger a_j}{N+c}.
\]
For $c\ge1$ the row $L=[a_0,\ldots,a_{N-1}]$ satisfies $LL^\dagger=(N+c-1)I$ on degree $c-1$. Hence the direct compression has spectrum contained in $\{1,1/(N+c)\}$, also true for $c=0$ when the second term vanishes. These computations tensor with the remaining registers.

For any projector $P$ write $D=\Pi P\Pi$ on the polynomial subspace. The squared norm leaking under its reflection is $4\norm{D-D^2}_{\op}$. For a nonsaturated bound with $t\ge1$ we have $(2t+1)\theta<\pi/2$, hence $\alpha<1/2$. Both types of queries leak at most $\sin(2\theta)$ in norm since $1/(N+c)\le\alpha$. The same holds for their controlled direct sum. Thus the angle to $\Pi$ grows by at most $2\theta$ per query. More explicitly, the angle of a unit vector to a subspace is the smallest $\arccos|\langle u|v\rangle|$ over unit vectors $v$ in it. Apply the triangle inequality through the query image of a closest vector. After $t$ queries the angle is at most $2t\theta$.

\textit{Terminal overlap.}
Let $Q$ be the projector testing all $p$ outputs pointwise. Each environment component of a vector in $\Pi$ is $A\ket{\psi^c}$ for a fixed linear map $A:\mathcal S_c\to\mathcal H^{\otimes p}$. Its input squared norm is $\Tr(A^\dagger A)/d_c$. Its accepted squared norm is at most
\[
   \int |\bra{\psi^p}A\ket{\psi^c}|^2\,d\psi
      \le\int\norm{A^\dagger\ket{\psi^p}}^2\,d\psi
      \le\Tr(A^\dagger A)/d_p .
\]
Sum over environment components. Since $d_c/d_p=\alpha$, the angle between the two subspaces is at least $\pi/2-\theta$. The final angle to the accepting space is at least $\pi/2-(2t+1)\theta$, proving \eqref{eq:exact} in the nonsaturated range. At $t=0$ the terminal estimate suffices for every $\alpha$. The remaining upper bound is one. A worst-case guarantee cannot exceed the Haar average.
\end{proof}

The direct reflection alone is a different resource. Hao, Li, Liu and Zhan~\cite[Theorem~4.6]{hao} establish the $\Theta(\sqrt N)$ constant-success scale for complex Haar states with $c=o(N)$ and ordinary controlled reflection access. Equation~\eqref{eq:exact} exhibits the effect of conjugate access for the same state ensemble.

\subsection{Counting the two kinds of queries separately}

\begin{prop}[Separate budgets and the leading constant]\label{prop:direct}
Fix in advance any order of $d$ direct-only slots and $a$ flexible slots. In a direct-only slot one may use the controlled direct reflection. In a flexible slot one may choose either reflection coherently. Identity skips are allowed throughout. Put $\phi=\arcsin(1/\sqrt{N+c})$. The optimal Haar mean success is at most
\[
       \sin^2\!\left(\min\{\pi/2,\ (2a+1)\theta+2d\phi\}\right).
\]
Up to absolute constants the optimum is $\min\{1,((a+1)\sqrt{c+1}+d)^2/N\}$. In particular, with direct access alone, $c=o(N)$ and fixed success target $0<\gamma\le1$, the least number of queries is
\begin{equation}\label{eq:direct}
          \left(\tfrac12\arcsin\sqrt\gamma+o(1)\right)\sqrt N .
\end{equation}
The leading constant holds for both Haar mean and worst-case success.
\end{prop}
\begin{proof}
In the nonsaturated regime the direct compression calculated in Theorem~\ref{th:haar} has leakage at most $\sin(2\phi)$ and $2\phi\le\pi/2$. Its unit eigenvalue contributes zero leakage. Thus a direct slot costs at most $2\phi$ in the angle estimate. A slot permitting both types costs at most $2\theta$ whenever $a>0$ and the bound is nonsaturated. The terminal angle is unchanged.

For the lower estimate one can use just the $a$ flexible slots as in Theorem~\ref{th:haar}. Alternatively leave the $c$ inputs untouched. Start with the known entangled pair $N^{-1/2}\sum_i\ket i\ket i$. Projecting its first half onto $\psi$ gives $\ket\psi\ket{\overline\psi}/\sqrt N$. Use the direct reflection on that half and the known reflection about the pair. This is a two-plane rotation with initial angle $\phi_0=\arcsin(1/\sqrt N)$, permitting attenuation for exact success as in Section~\ref{sec:limit}. With $d$ calls it attains $\sin^2(\min\{\pi/2,(2d+1)\phi_0\})$. Taking the better of the two strategies proves the order estimate since $\max\{x,y\}\ge(x+y)/2$ for nonnegative $x,y$.

For $a=0$ the necessary budget is at least $(\arcsin\sqrt\gamma-\theta)/(2\phi)$, and $\lceil(\arcsin\sqrt\gamma-\phi_0)/(2\phi_0)\rceil$ calls suffice for large $N$. Now $\theta=o(1)$ and $\phi,\phi_0\sim N^{-1/2}$. The lower bound is on average and the achieving strategy is uniform over inputs. This proves \eqref{eq:direct}. In particular perfect production has leading constant $\pi/4$.
\end{proof}

\section{A public verifier with independent row tags}\label{sec:construction}

A permutation of $M$ positions hides the logical label of each row. A shorter random tag permits coherent erasure of the position. Only the tag goes through a Fourier transform. Each row therefore needs $O(N)$ frequencies even though it has $\Theta(N^{3/2})$ possible positions.

\subsection{The classical table}

Use the public prime $q$ from \eqref{eq:note}, which exists by Bertrand's postulate. Let $K=\lceil512\sqrt N\rceil$ and $M=NK$. Set
\[
 \mathcal D=[M],\quad \zeta=e^{2\pi i/q},\quad
 L=N\left\lfloor\frac{q-1}{2N}\right\rfloor,\quad
 U=ML,\quad m=KL,\quad b=m/N .
\]
Thus $255N\le L\le(q-1)/2$ and $b$ is an integer. Positions $h\in\mathcal D$ form equal bins
\begin{equation}\label{eq:bins}
 a(h)=\lfloor h/K\rfloor,\qquad H_x=\{h:a(h)=x\},
 \qquad K_x=|H_x|=K,\qquad \nu=K/M=1/N.
\end{equation}
Sample independent uniform $s_x,g_z,\tau_z\in\F_q$ for $x\in[N]$, $z\in\mathcal D$. Independently choose a uniform permutation $\pi$ of $\mathcal D$. Set $h_z=\pi^{-1}(z)$ and $f_z=g_z-s_{a(h_z)}$. The sampled tables, including the list of row tags $(\tau_z)_z$, are hidden. Public access to their contents is through the queries below. In particular, $F$ reveals the tag of the row it returns. The note is given by \eqref{eq:note}.

A single classical word function has three types of addresses. At a position, or at a row with a proposed tag, its answers are
\begin{align}
 F(h)&=(z,\tau_z,f_z),\quad z=\pi(h),\label{eq:F}\\
 C(z,t)&=\begin{cases}
 (h_z,1,f_z)&t=\tau_z,\\
 (0,0,0)&t\ne\tau_z .
 \end{cases}\label{eq:conditional}
\end{align}
A hit at position zero is distinguished from a miss. The tag itself may be zero.

For the third type, a port $u=(z,y)$ has $1\le y\le2L$. The first $L$ frequencies form the left side and the remaining $L$ the right side. Give it group $a(h_z)$ and exponent $d(u)=g_z+y\tau_z$. Each side has $U$ ports with $m$ per group. Conditional on $\pi$, sample a uniform bijection $\Pi$ from left to right subject to
\begin{equation}\label{eq:balanced}
       \#\{\text{matches from group }x\text{ to group }x'\}=b
                    \quad\text{for every }x,x'\in[N].
\end{equation}
Independently shuffle each group on each side and pair their lists according to a fixed array of $b$ slots per cell. Each admissible matching has the same number of descriptions. Let $\sigma$ act by $\Pi$ on the left and $\Pi^{-1}$ on the right. Return
\begin{equation}\label{eq:G}
             G(u)=(w,\beta),\quad w=\sigma(u),\quad \beta=d(w)-d(u).
\end{equation}
Here $w$ uses the first two answer fields. All edges are accessible in both directions, including edges returning to the same row.

\paragraph{Boolean queries.}
Use two bits for the address type. Put $a_M=\lceil\log_2 M\rceil$ and $a_q=\lceil\log_2 q\rceil$. Pad the address payload and answer to $a_M+a_q$ and $a_M+2a_q$ bits. Invalid encodings return zero. The Boolean oracle at an address and mask returns the binary inner product of the mask with the answer. Its input length is $2+2a_M+3a_q=6n+O(1)$. Hadamards on the mask before and after one phase query give XOR of the entire word. We store $M+Mq+2ML=\Theta(N^{5/2})$ valid words. The full Boolean truth table, if materialized separately, has $2^{6n+O(1)}$ entries.

\subsection{Exact verification}

From $\ket x$ generate a uniform $h\in H_x$ by adjoining a uniform offset and using the public bijection. Load $F(h)$ by one word XOR. Apply phase $\zeta^{f_z}$ and use one XOR at $C(z,\tau_z)$ to erase $h$, a marker initialized to one, and $f_z$. The row and tag remain. Apply the positive Fourier transform to the tag and flag $y\notin[1,2L]$ as failure. The successful part is
\begin{equation}\label{eq:J}
 J\ket x=\frac1{\sqrt{Kq}}\sum_{h\in H_x}\sum_{y=1}^{2L}
          \zeta^{d(\pi(h),y)-s_x}\ket{\pi(h),y}.
\end{equation}
Write $W\ket u=\zeta^{d(\sigma(u))-d(u)}\ket{\sigma(u)}$. This is a Hermitian involution. Load $G(u)$, apply the phase $\zeta^\beta$, and negate the phase field. A second XOR from $G(w)=(u,-\beta)$ erases the old port and the negated field.

Each path from $x$ to $x'$ has exponent $s_{x'}-s_x$ after reversing the preparation. Its multiplicity is $2b$, counting both directions even on the diagonal. Hence
\begin{equation}\label{eq:block}
         J^\dagger WJ=\lambda P_{\psi_s},\qquad
         \lambda=\frac{2Nb}{Kq}=\frac{2L}{q}>\frac12 .
\end{equation}
The inequality follows from $2L>q-1-2N$ and $q>512N$. Attenuate the valid preparation by $1/\sqrt{2\lambda}$ using a known rotation. Complete this preparation to a unitary $D$. Extend $W$ to $\widehat W$ as follows. On successful preparation branches apply $W$ and preserve a separate clean marker. On all other branches flip this marker and act trivially on the data. The marker is untouched by $D$. Then $V=D^\dagger\widehat W D$ has clean block $A=P_{\psi_s}/2$.

Let $E$ embed the logical space with clean ancillas and $R_0=2EE^\dagger-I$. Expanding the two reflections gives
\begin{equation}\label{eq:three}
 E^\dagger(-V R_0 V^\dagger R_0 V)E=3A-4AA^\dagger A=P_{\psi_s}.
\end{equation}
Accept exactly when the ancillas are clean. Each traversal of $V$ uses two queries in $D$, two in $W$ and two in $D^\dagger$. A skipped branch uses an XOR target $\ket+$ fixed by the oracle. Three traversals give eighteen calls. Copying the decision and reversing the amplified test to clean both branches costs thirty-six calls in total.

\paragraph{Shorter addresses.}
For fixed $j\ge1$, split the answer into $j$ padded blocks and select the block in the address. Return zero on invalid selectors. The input length becomes
$2+a_M+a_q+\lceil\log_2j\rceil+\lceil(a_M+2a_q)/j\rceil$.
The test uses at most $18j$ calls. Each restricted query embeds in one full query by zero padding the mask. Thus for any fixed $\varepsilon>0$, taking $j\ge7/(2\varepsilon)$ gives at most $(5/2+\varepsilon)n+O_\varepsilon(1)$ input bits and the same upper security bound. The constant in the achieving strategy can depend on $\varepsilon$.

\section{Two tools for compressed computations}\label{sec:records}

\subsection{The permutation comparison and its cost}

We use the swap oracle and the Euclidean state estimate of Carolan and Majenz \cite[Definitions 3.1 and 3.6, Theorem 4.2, Eq.~(31), Corollary 4.17 and Eq.~(80)]{cm}. For a permutation on $m\ge3$ points the answer register has a distinct symbol $\bot$. A query swaps $\bot$ with the addressed value and fixes all other symbols. The oracle can be queried in either direction with coherent controls. For $l$ calls with $3l-1\le m$, the distance between the compressed state and the isometric image of the purified uniform experiment is at most
\begin{equation}\label{eq:cm}
 \epsilon_m(l)=\frac{60l}{\sqrt{m-l+1}}+
                         \frac{l(l+1)}{2(m-2l+1)}.
\end{equation}
The isometry acts on the private permutation memory. An accepting contraction on accessible registers commutes with that isometry, so the error in the square root of success is at most \eqref{eq:cm}. The same bound holds for an ideal cipher, a family of independent permutations of the same size with a coherent index. We use the state estimate because an additive probability comparison of the same order would be too large here.

The compressed database starts at the empty partial injection. For a query at $u$, each block consists of a base $D_0$ missing $u$ and its one-entry extensions $D_0+(u,w)$ over unused $w$. The unitary $C_u$ swaps the base with the normalized uniform extension vector and fixes the orthogonal complement. A query acts as $C_uX_uC_u$, with $X_u$ the answer swap for a stored entry and identity for an absent entry. For an inverse query invert the database, apply this rule and invert it back. A controlled skip can use a fixed address and an answer uniform over all $m+1$ symbols. Every swap fixes that answer, and $C_u^2=I$ restores the database.

For an internal operation $V_0$ preserving the address and scratch as controls and acting off this database,
\[
      (C_uX_uC_u)V_0(C_uX_uC_u)=C_u X_u V_0 X_u C_u .
\]
The two inner compressions commute through $V_0$ and cancel. The scratch starts and ends at $\bot$. Use an identity response when the loaded scratch is blank. A genuine zero reply is handled like any other value.

\subsection{Rotating a hit test on many factors}

\begin{lemma}[Rotations on zero or one hit]\label{lem:rotation}
In a tensor product let each slot have a designated unit hit vector. Write $P_{\le1}$ for the projector onto at most one hit. Rotate each hit vector $e_r$ to $\cos(\theta_r)e_r+\sin(\theta_r)v_r$ for a perpendicular unit vector $v_r$, by the real rotation in this basis of angle $\theta_r\in[0,\pi/2]$, fixing the orthogonal complement. For the product $V$ of these rotations,
\[
       \norm{(V-I)P_{\le1}}_{\op}\le\left(3\sum_r\theta_r^2\right)^{1/2}.
\]
Other commuting hit tests on spectator factors may be included in the count. If rotations fix blanks and hit vectors are occupied, the sum can be restricted to occupied rows on each sector of fixed occupied set.
\end{lemma}
\begin{proof}
Write $V=e^L$ with $L=\sum_r\theta_r(\ket{v_r}\bra{e_r}-\ket{e_r}\bra{v_r})$, where $e_r$ is a local hit and $v_r$ its perpendicular direction. On exactly $s$ hits, the sum raising the count has squared norm at most $(s+1)\sum_r\theta_r^2$. Indeed each output set of $s+1$ hits has at most $s+1$ predecessor sets. Apply Cauchy--Schwarz on predecessors, then sum over outputs. The lowering sum is bounded by adjunction from the $s-1$ sector, giving $s\sum_r\theta_r^2$. The two output counts are orthogonal. For $s=0,1$ the images also have opposite parity. Integrate $(V-I)f=\int_0^1 e^{tL}Lf\,dt$. Spectator tests may be diagonalized first. The last assertion follows by orthogonal direct sum.
\end{proof}

Suppose a unitary $U$ increases occupancy by at most one, and $D=U-I$ and $D^\dagger$ have range in at most one hit. Let $\delta$ be the preceding rotation bound for $V,V^\dagger$ on occupancy at most $k+1$. If the rotations preserve occupancy as above, conjugation costs at most $4\delta$ on occupancy at most $k$. Indeed
\[
          VDV^\dagger-D=(V-I)D+VD(V^\dagger-I).
\]
The first term costs $2\delta$. For the second let $P_k$ denote the cutoff and take the adjoint of $D(V^\dagger-I)P_k$. Commute $P_k$ through $V-I$ and apply the bound to $P_k D^\dagger$, since occupancy and hit count commute. Without a cutoff the same argument works with $P_k=I$.

\section{Direct simulation of a matching with prescribed counts}\label{sec:balance}

Fix the other setup data, in particular the groups of the ports. We compare two compressed computations by a contraction on their private memories. The contraction assigns edges to auxiliary slots and removes one uniform direction at each assigned slot. This permits coherent cancellation when endpoints are forgotten.

Write $L_i,R_j$ for the left and right groups indexed by $i,j\in[N]$, each of size $m$. Each side has size $U=Nm$. For clarity keep the following lemma slightly more general than the application. We allow any counts $b_{ij}$ with all row and column sums $m$. Write $m_i=m_j=s_0=m$ and $\varepsilon=\max_{i,j}|U b_{ij}/m^2-1|$. In our construction $\varepsilon=0$.
A word call keeps the address, direction and any instance index as unchanged controls and applies a unitary $Z_{uv}$ on accessible registers given the queried port $u$ and its mate $v$. We allow either direction, inverse responses and controlled skips. A blank reply acts as identity. The definition of $Z_{uv}$ uses no other information about the matching.

\begin{lemma}[Direct matching comparison]\label{lem:balance}
Suppose $\min_{i,j} b_{ij}\ge 2t+2$. Consider a computation using at most $t$ matching word calls, with initial state, intervening operations and final accepting contraction independent of the matching. Let $P_{\rm fix}$ be its mean success for a uniform matching with the given counts. Let $P_{\rm rec}$ be the success in the ordinary compressed permutation experiment on $U$ ports of Section~\ref{sec:records}, with word call $C_u Z_u C_u$ and no count restrictions. Then
\begin{equation}\label{eq:d6direct}
 \sqrt{P_{\rm fix}}\le\sqrt{P_{\rm rec}}+
 t\bigl(6\varepsilon+300\sqrt{(t+1)/s_0}\bigr).
\end{equation}
For an actual unrestricted permutation in place of $P_{\rm rec}$ one may use $400$ in place of $300$. Independent copies of the experiment may be queried with a coherent index, using the total call budget.
\end{lemma}

\begin{proof}
There is nothing to prove for $t=0$. Assume $s_0\ge64(t+1)$, as the displayed error otherwise exceeds one. We keep all algorithm registers, including purification registers, implicit.

\paragraph{Two independent families of shuffles.}
Make a set of $U$ slots partitioned into cells $B_{ij}$ of sizes $b_{ij}$. Let $I_i=\bigcup_j B_{ij}$ and $J_j=\bigcup_i B_{ij}$. Choose independent uniform bijections
\[
                 \alpha_i:I_i\to L_i,\qquad \beta_j:J_j\to R_j.
\]
Each slot $a\in B_{ij}$ pairs $\alpha_i(a)$ with $\beta_j(a)$. Every matching of the required type has $\prod_{ij} b_{ij}!$ descriptions. On a left query at $u\in L_i$ load $a=\alpha_i^{-1}(u)$, load $v=\beta_j(a)$, apply $Z_{uv}$ and reverse the two loads. A right query exchanges the roles. Group indices computed from an address or a slot can be erased with that same control.

Use the swap comparison in Section~\ref{sec:records} on these shuffles. Group all bijections into one indexed family by fixed relabelings. There are at most $4t$ swaps, with directions and skips controlled coherently. The hypotheses hold by the bound on $s_0$. Writing $\delta=\sqrt{(t+1)/s_0}$, the change in the square root of success is at most
\[
 \epsilon_{s_0}(4t)\le\left(240\sqrt{8/15}+8/7\right)t\delta <177t\delta .
\]
Indeed $s_0-4t+1\ge15s_0/16$, $s_0-8t+1\ge7s_0/8$ and $\sqrt{s_0}\ge8\sqrt{t+1}$ in \eqref{eq:cm}. The same indexing works with any number of independent matching instances. Write $P_{\rm sh}$ for success after this replacement.

Describe each compressed shuffle by slot entries with alphabet $\bot$ and the ports of its group. Extend to arbitrary tensors of entries. At a fixed left address $u\in L_i$ the first and last compressions are the same operation $C^\alpha$. Fix all positions and values in $I_i$ different from $\bot,u$, and swap the all-blank vector on the remaining positions with the uniform single insertion of $u$ there. An empty set of positions gives identity. The middle operation $B^\alpha$ acts only for a unique occurrence of $u$ in $I_i$. If it is at $a\in B_{ij}$, apply the compressed $\beta_j$ lookup at $a$, with response $Z_{uv}$ and erasure. Explicitly, swap the blank at $a$ with the uniform vector on right ports unused elsewhere in $J_j$, apply the response controlled by that entry, then repeat the swap. Count repeated spectator values once and take the swap to be identity if no value is available. Thus
\[
                       C^\alpha B^\alpha C^\alpha
\]
is unitary on the enlarged memory. On valid records this is exactly the compressed computation. Indeed the two inner compressions for loading and erasing the first answer commute through the controlled second lookup and cancel. The answer swaps then flag the unique hit and clear that flag. The same cancellation applies at the second lookup. An absent first answer skips the second lookup.

\paragraph{Assigning ordinary records to slots.}
Let $D$ be an ordinary partial matching, with $d_{ij}$ edges in cell $(i,j)$. Define $\mathcal I$ by assigning its edges uniformly in superposition to distinct compatible slots, with amplitude
\[
                \left(\prod_{ij}(b_{ij})_{d_{ij}}\right)^{-1/2},
           \qquad (b)_d=b(b-1)\cdots(b-d+1).
\]
An assigned slot stores both ports of its edge. The assignment determines $D$, so this is an isometry for $|D|\le t+1$. Extend it by zero on larger records. The assigned space is the orthogonal sum, over subsets $A$ of slots, of tensors with one factor $\C^{L_i}\otimes\C^{R_j}$ for each $a\in A\cap B_{ij}$. Permit repeated ports in this larger space.

Let $\ell_i,r_j$ denote the normalized uniform vectors of $L_i,R_j$. On the summand $A$ put
\[
  K_A=\bigotimes_{i,j}\ \bigotimes_{a\in A\cap B_{ij}}
     \left(I-\ket{\ell_i r_j}\bra{\ell_i r_j}\right),
             \qquad K=\bigoplus_A K_A .
\]
For $a\in A$ exchange $\ell_i$ with $\bot$ on the left and $r_j$ with $\bot$ on the right, fixing the remaining orthogonal directions. For $a\notin A$ insert a pair of blanks. This defines an isometry $Q$ on the range of $K$. Each assigned pair retains at least one occupied entry after these exchanges, so the raw tensors arising from different $A$ are orthogonal. Our comparison map is the contraction
\[
                              \Gamma=QK\mathcal I .
\]
It takes the empty database to the empty shuffle memories. After the exchanges, the range at each assigned slot is the tensor product of the transformed port spaces with the double blank projected out. Its image need not consist of partial injections, which explains the unitary extensions above. In fact $\Gamma$ need not preserve norm. The normalized uniform sum of all single edges in any fixed cell is sent by $\mathcal I$ to a superposition over its slots with pair $\ket{\ell_i r_j}$ in the assigned slot. Thus $K$ kills that vector.

\paragraph{Compression in the assigned space.}
Fix $u\in L_i$. On assigned partial matchings let $C^A$ swap each base with no $u$ with its unit vector of extensions by $(u,v)$ in an unused slot $a\in I_i$. For a base of size $d$ the amplitude at each such $a\in B_{ij}$ and each unused $v\in R_j$ is
\begin{equation}\label{eq:d6extension}
                \frac{1}{\sqrt{(U-d)(b_{ij}-d_{ij})}} .
\end{equation}
The vector is normalized since each of the $U-d$ unused mates contributes total squared weight $1/(U-d)$. We need only blocks of base size at most $t$, where all denominators are positive. Distinct bases have disjoint extensions by deletion of the unique $u$ edge. Fix the orthogonal complement of the swap planes. Then on ordinary records of size at most $t$,
\begin{equation}\label{eq:d6assign}
                    C^A\mathcal I=\mathcal I C_u .
\end{equation}
Indeed, given a base assignment, the next assignment in a chosen cell is uniform among its remaining slots. This proves the identity on each base and its uniform extension. For any fixed unused $v$, the inner product of the assigned $(u,v)$ extension with the swap vector over a particular assigned base is the amplitude of that base assignment divided by $\sqrt{U-d}$. Hence combinations perpendicular to the ordinary uniform extension are fixed as well.

Let $C^0$ be the following unitary on the full assigned space. From a base with no $u$ in $I_i$ insert $\ket u\ket{r_j}$ uniformly over the unassigned $a\in I_i$, and swap the two vectors. No restrictions are imposed on the other ports. Different bases again give orthogonal blocks by deleting the unique $u$ entry. Use identity for no available slot and on the orthogonal complement. For a valid base of size $d\le t$, the extension vectors of $C^A$ and $C^0$ differ by at most
\begin{equation}\label{eq:d6hell}
                         \varepsilon+3\sqrt{2t/s_0}
\end{equation}
in norm. To see this, first replace the uniform vector of unused right ports in each group by $r_j$, at cost at most $\sqrt{2t/s_0}$ by their overlap. The remaining difference equals the Euclidean distance of the square roots of the two group laws
\[
     \frac{m_j-d_{\cdot j}}{U-d},\qquad
     \frac{b_{ij}-d_{ij}}{m_i-d_{i\cdot}},
\]
where a dot denotes summation. Restoring the deleted objects costs at most $\sqrt{2d/U}$ and $\sqrt{2d_{i\cdot}/m_i}$ respectively. Indeed deleting a fraction $x$ of a uniform list and renormalizing changes its square-root vector by at most $\sqrt{2x}$, and grouping is contractive by the reverse triangle inequality in each group. Before deletion the two group laws are $m_j/U$ and $b_{ij}/m_i$, whose square-root distance is at most $\varepsilon$ by the relative count bound. This proves \eqref{eq:d6hell}. For perpendicular unit vectors $v,w$ the swap is $I-(v-w)(v-w)^\dagger$, so changing an extension vector costs at most three times its distance. The enlarged blocks for different bases stay orthogonal. Thus the bound applies in operator norm on valid inputs, including inputs already containing $u$.

\paragraph{Aligning hit tests and blanks.}
Put
\[
  e=\frac{\ket u-m_i^{-1/2}\ket{\ell_i}}{\sqrt{1-1/m_i}},
                  \qquad \delta=\sqrt{(t+1)/s_0}.
\]
We use the following consequence of Lemma~\ref{lem:rotation}. Conjugating by a product of rotations taking $\ket u$ to $e$ costs at most $7\delta$ on inputs of size at most $t$ for the operations below. In assigned space the rotation acts on each assigned left factor in $I_i$ and preserves $A$. In shuffle space it fixes blanks and acts on the occupied left factors in $I_i$. The angle is $\arcsin(1/\sqrt{m_i})$. In either case the unitary minus identity and its adjoint have range on at most one hit, and the relevant size (assigned pairs or occupied left entries) increases by at most one.
To spell out the cutoff argument, write $V$ for the product rotation, $D$ for the unitary minus identity, and $P_t$ for the size cutoff. In
\[
       (VDV^\dagger-D)P_t
       =(V-I)DV^\dagger P_t+D(V^\dagger-I)P_t
\]
apply the rotation estimate on at most $t+1$ active factors to the first term. For the adjoint of the second, commute $P_t$ through $V-I$ and apply the estimate to $P_tD^\dagger$. The hit count commutes with the cutoff. These bounds apply to arbitrary superpositions of spectator registers.

Write $C^\circ$ for the conjugate of $C^0$ by the assigned rotation. It inserts $e\otimes\ket{r_j}$ into an unassigned slot, with the no-hit condition now using $e$. In the shuffle compression $C^\alpha$ first restrict insertions and deletions to slots whose right entry is blank. For fixed right entries and left spectators, use the same base and omit slots with occupied right entries from the uniform extension, renormalizing it. A hit at an omitted slot is then fixed. On inputs with at most $t$ occupied entries on each side this changes the compression by at most $5\delta$, since at most $t$ of at least $m_i-t$ eligible positions are omitted in each such block. Rotate the resulting left hit to $e$ as above and call the result $\widetilde C$.

These operations satisfy the exact identity
\begin{equation}\label{eq:d6inter}
                       \widetilde C QK=QK C^\circ .
\end{equation}
Here are both directions of the local calculation. Let $J$ be the insertion part of $C^\circ$ from bases with no $e$ hit in $I_i$ and at least one unassigned slot there. Let $J'$ be its raw analogue, inserting $e\otimes\ket\bot$ into a double blank, with the same no-hit test. Extend these partial isometries by zero off their initial spaces. We claim
\[
                 J'QK=QKJ,\qquad (J')^\dagger QK=QKJ^\dagger .
\]
Indeed, on the range of $K$ an assigned pair maps under $Q$ into the orthogonal sum
\[
 (\ell_i^\perp\otimes r_j^\perp)
 \ \oplus\ (\ell_i^\perp\otimes\C\ket\bot)
 \ \oplus\ (\C\ket\bot\otimes r_j^\perp)
\]
at a slot in $B_{ij}$. Thus the $s_A=|I_i\setminus A|$ available slots are exactly the double blanks there. The hit test passes through $Q$ since $e\perp\ell_i$. Insertion on either side has coefficient $1/\sqrt{s_A}$ at each available slot when $s_A>0$. For deletion, a unique hit in $I_i$ is required. At such a slot the raw contraction against $e\otimes\ket\bot$ equals the assigned contraction against $e\otimes\ket{r_j}$. Both carry coefficient $1/\sqrt{s_A+1}$, computed on the restored base. A hit with occupied right entry gives zero under this contraction. On the kernel of $K$ it suffices to consider a tensor with a defective pair $\ket{\ell_i r_j}$ in some cell, using that cell's indices. Insertion leaves this pair in place and deletion cannot remove it. Both right sides therefore vanish there. Finally, each swap equals $I-J^\dagger J-JJ^\dagger+J+J^\dagger$ with its own insertion. This proves \eqref{eq:d6inter} without taking an adjoint through a contraction. Combining \eqref{eq:d6assign}--\eqref{eq:d6inter} and contractivity gives, on ordinary records of size at most $t$,
\[
                \norm{C^\alpha\Gamma-\Gamma C_u}_{\op}
                         \le 3\varepsilon+32\delta,
\]
where the norm restricts the domain to that cutoff. Indeed the assigned extension costs at most $3(\varepsilon+3\sqrt{2t/s_0})\le3\varepsilon+13\delta$. Omitting raw slots costs at most $3\sqrt{2t/(s_0-t)}\le5\delta$. Each of the two changes of hit direction costs at most $4\sqrt{3(t+1)}\arcsin(1/\sqrt{s_0})\le7\delta$ by Lemma~\ref{lem:rotation}, using $s_0\ge128$ and $\arcsin x\le x/\sqrt{1-x^2}$.

\paragraph{The response at a hit.}
In assigned space let $B^0$ apply $Z_{uv}$ at the unique left hit, controlled by the right port at that slot, and act trivially if there is no unique hit. Exactly $B^0\mathcal I=\mathcal I Z_u$ on the ordinary cutoff. In $B^\alpha$ replace both right compression swaps by the swap of $\bot$ with $r_j$. With at most $t$ occupied right entries, the two uniform vectors have distance at most $\sqrt{2t/s_0}$, and the spectators of this right lookup are unchanged. The replacement costs at most $6\sqrt{2t/s_0}$ in norm, uniformly over the left hit location. The result acts on the right factor by the response conjugated by the same exchange as in $Q$.

Rotate the left hit from $\ket u$ to $e$ on both sides, at total cost at most $14\delta$ by the preceding argument. Both responses minus identity and their adjoints are supported on exactly one left hit. The rotated responses intertwine exactly through $QK$. In fact the hit projections pass through the exchanges and commute with $K$, and at a hit the pair projection acts as identity on $e\otimes\C^{R_j}$. The right response on that factor is precisely the one transported by $Q$. This proves
\[
                    \norm{B^\alpha\Gamma-\Gamma Z_u}_{\op}
                              \le 23\delta
\]
on the same cutoff, since $6\sqrt{2t/s_0}+14\delta\le23\delta$. The entire proof with the two sides exchanged gives the estimates for a right address.

\paragraph{Accumulation and controls.}
Every ordinary compressed word touches only the edge at its own address. After $k$ words there are at most $k$ edges, and within the next word at most $k+1$, since both compressions use the same address. Thus all three comparisons apply to the ordinary prefixes for $k<t$. The shuffle input to each local estimate is the image under $\Gamma$ of such a prefix, so each side has at most $t$ occupied entries there. No sparsity assumption is needed on the propagated difference, on which the exact extended shuffle operations are unitary. The bounds are uniform on unchanged address and direction controls, so orthogonal summation gives the same bound for any coherent word. For independent matchings take the tensor product of the contractions, using one factor's estimate at the selected index and contractivity elsewhere.

Two compressions and one response therefore cost at most $6\varepsilon+87\delta$ per word. The two initial vectors agree under $\Gamma$. All operations independent of the matching memory commute through it. Telescoping, applying the final accepting contraction and using $\norm{\Gamma}_{\op}\le1$ give
\[
                \sqrt{P_{\rm sh}}\le\sqrt{P_{\rm rec}}+
                                    t(6\varepsilon+87\delta).
\]
Restoring the shuffle comparison proves \eqref{eq:d6direct}. An ordinary compressed word uses two swaps on $U$ points. Since $U\ge s_0$, a further comparison costs at most $\epsilon_U(2t)\le90t\delta$ by the same estimates. This gives the variant with an actual unrestricted permutation. Independent setup data can be averaged by the $L^2$ triangle inequality.
\end{proof}

\paragraph{A two-sided comparison.}
One can also bound $|\sqrt{P_{\rm fix}}-\sqrt{P_{\rm rec}}|$ by the same error. To see why the kernel causes no loss, write $W^\circ$ for either rotated assigned operation and $\widetilde W$ for its modified, rotated shuffle counterpart. We proved $\widetilde W QK=QK W^\circ$. Thus $W^\circ$ preserves $\ker K$ and commutes with $K$ by finite-dimensional unitarity. The isometry $\widehat Q f=QKf\oplus(I-K)f$ into the direct sum of the shuffle and assigned spaces satisfies
\[
                 (\widetilde W\oplus W^\circ)\widehat Q=\widehat Q W^\circ.
\]
Extend the actual shuffle operation to $W^\alpha\oplus W^\circ$. The run starting from empty stays in the first summand. The shuffle perturbation acts only there and the assigned perturbation is transported isometrically. The preceding telescoping argument now compares the final vectors under $\widehat Q\mathcal I$, an isometry on all ordinary prefixes used here. Apply the accepting contraction and the reverse triangle inequality. For several independent instances use the tensor product of the enlarged private memories and isometries.

\section{Reduction to independent records}\label{sec:reduction}

\subsection{Query schedule and range}\label{sec:schedule}
The order of simulation will matter. We first compare the two permutation layers for a Boolean query with its original parity target. We expand a parity operation into modular additions only after both comparisons.

Throughout the upper bound put $p=c+1$ and $B=3T+1$. We work in the range
\begin{equation}\label{eq:range}
           p(T+1)^2\le N/512,\qquad d=\sqrt{p/N},\qquad \gamma=\sqrt{B/M}.
\end{equation}
Outside it probability one suffices for \eqref{eq:concrete}. Since $B\le (T+1)^2$ for integral $T\ge0$, $B\le3(T+1)$ and $M\ge512N^{3/2}$,
\[
 \frac{4Bp}{N}\le\frac1{128},\qquad
 \frac{\gamma}{d}\le\sqrt{\frac{3}{512\sqrt{512}}}<\frac1{62}.
\]
Also $N\ge512$, $q>2p$, $M\ge6400B$, and $N\ge2048$ for $T\ge1$.

\paragraph{One public query.}
Write $C_0(z,t)$ for $C(z,t)$ with its final field set to zero. We simulate the original Boolean oracle with access to $F,C_0,G$. The three stages use the original type and address as unchanged controls.
\begin{center}
\small
\begin{tabular}{@{}llll@{}}
\toprule
Type & First gate & Middle parity & Last gate\\
\midrule
$F$ & Skip & $F$ at the original position & Skip\\
$C$ & XOR $C_0$ & $F$ at the loaded position on a hit & XOR $C_0$\\
$G$ & Skip & $G$ at the original port & Skip\\
\bottomrule
\end{tabular}
\end{center}
Invalid addresses skip all three stages. In the $C$ branch allocate a fresh zeroed position and marker for this slot. Apply their masked parity to the response after loading them. The marker distinguishes position zero from a miss. On a hit use only the phase field in the middle call, since $F(h_z)$ contains the same $f_z$ as $C(z,\tau_z)$. On a miss skip the middle call. Preserve the loaded position and marker as controls until the last XOR.

In the actual experiment the last XOR restores the private register. In each comparison experiment retain that register, never reuse it, and ignore it in the accepting test. The intervening $F$ query can change a compressed row record. Appendix~\ref{sec:residue} gives an explicit case in which the register fails to clear. The swap scratch of Section~\ref{sec:records} is separate and always clears within one lookup.

\subsection{Comparing the permutation layers}
Fix $s,g,\tau,\pi$ and the ideal final test controlled by $s$. There is at most one matching parity per public query. Apply Lemma~\ref{lem:balance} with $t=T$, $m=KL\ge255M$, $\varepsilon=0$ and $b=KL/N\ge2T+2$. Its response applies the addressed parity given the mate and the two endpoint phases. The comparison gives the ordinary compressed matching with an empty initial database. Its response rule is independent of $\pi$. Its evolving records can become correlated with $\pi$ through the algorithm. The comparison map depends on $\pi$, but has been eliminated from the inequality for each fixed $\pi$.

Average over $\pi$ by the $L^2$ triangle inequality, then apply Section~\ref{sec:records} to the row permutation. The new outer database is workspace for this comparison. The original adversary still has no direct access to it. The two conditional XORs each require a load and erasure in the inverse direction. The potential middle $F$ requires a forward load and erasure. Thus at most $6T$ row swaps suffice, with a coherent skip on the $G$ branch of the middle operation.

Let $P_{\rm comp}$ be success with the two ordinary compressed records. We obtain
\begin{equation}\label{eq:transfer}
 \sqrt{P_{\rm real}}\le\sqrt{P_{\rm comp}}+
 300T\sqrt{(T+1)/m}+\epsilon_M(6T)
 \le \sqrt{P_{\rm comp}}+2.7T/\sqrt N .
\end{equation}
For $T\ge1$, we have $m\ge64(T+1)$, $18T-1\le M$, $(6T+1)/\sqrt M\le 6/(512N^{1/4})<1/512$ and $M/N\ge512\sqrt{2048}$. Substitution in \eqref{eq:cm} gives $\epsilon_M(6T)\le366T/\sqrt M<2.41T/\sqrt N$. The matching contribution is at most $300T/(\sqrt{255\cdot512\sqrt{512}}\sqrt N)<0.18T/\sqrt N$. At zero queries both errors vanish. The supplied notes and the ideal test never access a replaced permutation. The same comparison applies to coherently indexed families with the total query budget.

\subsection{Expanding the middle operation}
For either middle type $F,G$, use a clean word in $\mathbb Z_M\times\F_q\times\F_q$, with padded binary encodings for the parity. A mate's frequency is the actual integer $y'\in[1,2L]\subset\F_q$. On absence use the zero word. Let $C_u$ denote the corresponding compression, and $Z_+$ and $Z_-$ the controlled modular addition and subtraction of a stored word, both identity on absence. For the parity action $A_{\rm par}$ controlled by the loaded word we have
\[
 (C_u Z_- C_u)\, A_{\rm par}\, (C_u Z_+ C_u)=C_u Z_- A_{\rm par} Z_+ C_u .
\]
The two inner compressions cancel because $A_{\rm par}$ leaves the address and record untouched. The right side restores the clean word even on absence. Thus the middle gate is simulated exactly by two modular calls. The first and last conditional XORs remain single operations. Each modular matching call has the form
\begin{equation}\label{eq:CZC}
                         C_u Z_u C_u .
\end{equation}
Subtraction is conjugate to addition by negating the answer, so we describe the addition direction. On a phase target of frequency $t'$ in the convention $q^{-1/2}\sum_v\zeta^{-t'v}\ket v$, a stored edge contributes at each endpoint $(z,y)$ the factor
\begin{equation}\label{eq:phase}
    \zeta^{\Delta(g_z+y\tau_z)},\qquad
     \Delta=-t'\ \text{at the address},\qquad \Delta=t'\ \text{at the mate}.
\end{equation}
Finally average over $s,g,\tau$ and purify their registers, since they act only as computational controls. All subsequent bounds apply to this exact compressed experiment.

\subsection{Phase registers and row slots}\label{sec:slots}

Use Fourier labels $S\in\F_q^N$ for $s$ and $R\in\F_q^M$ for $g$, with the positive sign, for example $\ket{\widehat S}=q^{-N/2}\sum_s\zeta^{S\cdot s}\ket s$. Write $m(\mathbf x)=\sum_i e_{x_i}$ for the histogram of the input tuple, reducing integer histograms into the field. Here $e_x$ is a unit coordinate vector. Initially $S=m(\mathbf x)$ in superposition and $R=0$. On a stored $F$ reply at row $r$ with phase frequency $t$ and $a(h)=x$, the updates are
\begin{equation}\label{eq:update}
             R_r\longmapsto R_r+t,\qquad S\longmapsto S-t e_x .
\end{equation}
For a stored $G$ edge add the increment $\Delta$ of \eqref{eq:phase} at each endpoint to its $R$ entry and leave $S$ unchanged. The conditional lookup $C_0$ leaves both $R,S$ unchanged.

Represent the row permutation database by inverse slots with raw symbols $\bot$ and $h\in\mathcal D$. Valid records have distinct nonblank positions. Enlarge to arbitrary slot tensors, using unitary extensions that agree on valid records. Each row also holds its independent tag register. Define
\[
 \ket{\omega_0^h}=M^{-1/2}\sum_h\ket h,\qquad
 \ket{\omega_b^\tau}=q^{-1/2}\sum_t\zeta^{bt}\ket t,\qquad
 \ket{\omega_b}=\ket{\omega_0^h}\ket{\omega_b^\tau}.
\]
In the first register exchange $\ket\bot$ with $\ket{\omega_0^h}$ by $A$, fixing their common orthogonal complement. Call the extra direction $\ket\bot$ after the transformation $\ket\star$. A row starts in $\ket{\omega_0}$. Occupancy is the orthogonal complement of this joint blank. The no-star subspace omits all $\ket\star\otimes v$ directions. The label subspace $\mathcal H_x$ has $h\in H_x$ and arbitrary tag. Denote its projector by $P_x$. Each mode has squared norm $\nu$ in each bin. The tag part of \eqref{eq:phase} gives the exact shift
\begin{equation}\label{eq:shift}
         \ket{\omega_b}\longmapsto\ket{\omega_{b+\Delta y}} .
\end{equation}

We will use a bound on joint occupancy to limit the number of raw nonblank positions. In the transformed coordinates the projector for a raw nonblank position satisfies
\[
 (I-\ket{\omega_0^h}\bra{\omega_0^h})\otimes I_\tau
           \preceq I-\ket{\omega_0}\bra{\omega_0}.
\]
The two projectors commute, so a cutoff on the latter count implies the same cutoff on the former, including on superpositions.

For an inverse lookup at $r$, fix the other position entries and exchange the raw blank with the uniform vector of positions unused elsewhere. On repeated entries use the set of distinct occupied values, and if none are available take identity. With at most $l\le M/2$ other occupied rows the two uniform vectors have overlap at least $\sqrt{1-l/M}$, hence distance at most $\sqrt{2l/M}$. The swap of orthogonal unit vectors $v,w$ is $I-(v-w)(v-w)^\dagger$. Its difference from $A$ has norm at most $4\sqrt{l/M}$. The spectator entries are unchanged in this lookup. Replacing both inverse compressions by $A$ costs at most $8\sqrt{l/M}$ on the stated cutoff. In transformed coordinates the resulting ideal $C_0$ on no-star inputs is controlled by the actual position and tag. This substitution is used only to estimate one step.

\section{A histogram invariant on forests}\label{sec:good}

\subsection{Charges and competing roots}

Let $D$ denote the outer database. Each stored pair is an undirected edge of a multigraph $\mathcal T(D)$ on the single row set $\mathcal D$. Retain the frequency $y_{e,u}$ at each incidence at row $u$. All these frequencies at a given row are distinct. Indeed the two orientations use disjoint nonzero frequency sets and the database is a partial injection. Count a loop as a cycle of length one and parallel edges as a cycle of length two. Write $V(D)$ for all incident rows. Include isolated rows as singleton trees.

Fix $D,R,S$. A cycle makes the good subspace zero. For a forest let the charge of a tree $C$ be $A_C=\sum_{u\in C}R_u$ in $\F_q$. We call the tree neutral if $A_C=0$ and charged otherwise. Choose one root per tree. At the two ends of an edge put opposite field elements $\delta_{e,u}=-\delta_{e,v}$. Impose at every nonroot $u$ the constraints
\begin{equation}\label{eq:pins}
     \sum_{e\ni u}\delta_{e,u}=R_u,\qquad
     \text{slot at }u=\ket{\omega_{W_u}},\qquad
                     W_u=\sum_{e\ni u}\delta_{e,u} y_{e,u}.
\end{equation}
These edge values are unique. The contribution at the endpoint on the side away from the root is the sum of $R$ on that side, by summing the equations and cancelling internal pairs. Conversely these cut sums satisfy all nonroot equations by partition into child subtrees.

For each incidence let $b_{e,u}$ be minus the sum on the side of $C\setminus e$ opposite $u$, and $W_u^0=\sum_{e\ni u}b_{e,u}y_{e,u}$. If $e$ is the first edge from a nonroot $u$ to its root, the prescribed mode is
\begin{equation}\label{eq:direction}
                    w_{u,e}=W_u^0+A_C y_{e,u}.
\end{equation}
Indeed that edge alone has its incidence contribution increased by $A_C$. In a neutral tree the mode is independent of the root. In a charged tree all directions at $u$ give distinct modes since multiplication by $A_C\ne0$ is injective in the field. This is the reason for using the same prime field for the phase and the scalar frequencies. Also $W_u^0$ is independent of $R_u$.

\subsection{Defining the subspace}

No slot may have a star component. In a neutral component use the span over root choices with arbitrary root vector and all nonroots prescribed. Equivalently this is the orthogonal sum of the tensor with all modes prescribed and the spaces with just one slot perpendicular to its prescribed mode. Treat this physical neutral space as an auxiliary factor.

Fix a public total order on the rows, independent of all records. Write $v\succ u$ if $v$ has higher priority. At any vertex of a charged tree define on the no-star space
\begin{equation}\label{eq:priority}
           D_u=I-\sum_{e=\{u,v\}:\,v\succ u}
                        \ket{\omega_{w_{u,e}}}\bra{\omega_{w_{u,e}}}.
\end{equation}
The subscript $u$ distinguishes this projector from the outer database $D$. An actual charged root $u$ with logical label $x$ uses the image $D_u\mathcal H_x$. Apply $D_u$ \emph{after} restricting to the bin. The projected vector may have support in other bins. Its nonroots still use \eqref{eq:pins}.

Write $X=(x_C)_C$ for the labels of the charged roots, in any fixed component order. Put
\[
     \mathcal M_c=\{m\in\mathbb Z_{\ge0}^N:\ \sum_x m_x=c\}
                    \quad\text{viewed in }\F_q^N .
\]
With no charged trees, the phase histogram constraint is the nonnegative multiplicity condition used by Hao et al.~\cite[Lemmas~4.3 and~4.5]{hao}. For an arbitrary forest we require the following correction on the coefficient labels.
\begin{equation}\label{eq:allowed}
                     S+\sum_{C:\,A_C\ne0} A_C e_{x_C}\in\mathcal M_c .
\end{equation}
Take the span of the indicated vectors and the direct sum over the orthogonal controls $D,R,S$, with arbitrary algorithm workspace. Denote its orthogonal projector by $P$. An unmarked isolated slot ($R_u=0$) is free within the no-star space. A charged isolated row has $D_u=I$. The initial state is good. The projections in \eqref{eq:priority} can change the span relative to allowing unrestricted roots. We account for this when a leaf is added as well as when it is deleted.

\begin{lemma}[Allowed bins]\label{lem:fiber}
If $c<q$, fix all but one charged label in \eqref{eq:allowed}. Its permitted bins are either all of $[N]$ or at most $c+1$ labels.
\end{lemma}
\begin{proof}
Write the constraint as $B+A e_x\in\mathcal M_c$, $A\ne0$. If any admissible $x$ lies outside $\operatorname{supp}B$, the representative of $A$ is an integer $a\in[1,c]$ and the representatives of $B$ are nonnegative of total $c-a$. Every label then works since no coordinate can wrap around $q$. Otherwise all admissible labels lie in $\operatorname{supp}B$. A single admissible $x$ proves that this support has size at most $c+1$, since $B$ differs from a histogram at only one coordinate. Empty fibers are harmless.
\end{proof}

\begin{lemma}[Synthesis and lift]\label{lem:split}
Fix a forest and $R$. For each tuple of charged roots take the tensor product of their full no-star spaces with the physical neutral and workspace factors. Take the Hilbert direct sum over such root tuples. Define $\Lambda$ by applying the root projectors, inserting prescribed nonroots and summing. It is independent of $S,c$. On its entire domain $\norm\Lambda_{\op}\le1$.

Let $\mathcal A_{S,c}$ be the coefficient space supported on \eqref{eq:allowed} before the root projections. For $c<q$ and $f$ in this space orthogonal to the kernel of $\Lambda$ restricted to it,
\begin{equation}\label{eq:lift}
       \norm{\Lambda f}^2\ \ge\
              (1-p\,\nu\, |E(\mathcal T(D))|)\norm f^2 .
\end{equation}
When the factor is positive the minimum-norm coefficient representative of any good vector has norm at most the physical norm divided by the square root of this factor.
\end{lemma}
\begin{proof}
If two root choices in a tree are at distance at least two, an internal path vertex receives different prescribed modes. At distance one the lower-priority root is projected perpendicular to its prescribed mode when the other endpoint is chosen. Distinct root tuples therefore have orthogonal images. Within each tuple the map is a product of contractions and isometries even if all bins are permitted.

Within one tuple and at one root $u$, hold all other preprojection bins fixed. If the fiber in Lemma~\ref{lem:fiber} is full, $\ker D_u$ tensored with these other bin spaces lies in the restricted kernel, independently of the other projections. Orthogonality to that kernel forces $(I-D_u)f$ to vanish there. On any remaining fiber $F$, put $E=I-D_u$ and let $P_F$ be the projector onto the bins in $F$. Since the excluded modes have a common flat position factor and orthogonal tag factors, $E P_F E=(|F|/N)E$. Thus the squared loss is at most $p\nu$ times the squared fiber norm when $E\ne0$. Sum over orthogonal other-bin fibers. The projections on distinct root factors commute and $I-\prod_u D_u\preceq\sum_u(I-D_u)$. Each root with a nonzero exclusion has a higher-priority incident neighbor, and each edge witnesses this for at most one endpoint. Summing over roots and tuples proves the bound, including with entangled auxiliary vectors.
\end{proof}

\paragraph{Stored edge phases.}
For a stored edge $e=\{u,v\}$ in a forest put $\Delta_u=-t'$ at the queried endpoint and $\Delta_v=t'$ at its mate, as in \eqref{eq:phase}. The updates $R'_u=R_u+\Delta_u$ and $R'_v=R_v+\Delta_v$ preserve $A_C$. Adding $\Delta_u,\Delta_v$ to the corresponding edge values in \eqref{eq:pins} preserves the nonroot equations for every root choice. At $u$ the far-side sum across $e$ changes by $-\Delta_u$, so the new reference mode is $\widetilde W_u^0=W_u^0+\Delta_u y_{e,u}$. The same calculation holds at $v$. At any other vertex both changes are in one branch and cancel.

The operator on the row slot at $u$ is
\[
 U_u= I_h\otimes\sum_{a\in\F_q}\zeta^{\Delta_u y_{e,u}a}\ket a\bra a,
 \qquad U_u\ket{\omega_b}=\ket{\omega_{b+\Delta_u y_{e,u}}}.
\]
Every prescribed direction at $u$ undergoes that same shift by \eqref{eq:direction}. Thus $\widetilde D_u U_u=U_uD_u$ for charged roots, and $P_xU_u=U_uP_x$ for every bin since $U_u$ acts on the tag alone. The update also carries each neutral root summand to the corresponding new summand. Hence the charged labels and \eqref{eq:allowed} can be kept unchanged. Blank replies act trivially on the hidden labels.

\subsection{Support bounds for exact and projected inputs}\label{sec:budget}
Under the schedule in Section~\ref{sec:schedule}, there are at most $2T$ middle modular words and $2T$ conditional XORs. A $G$ word increases $|D|$ by at most one since both compressions address the same port. It increases $|\operatorname{supp}R|$ by at most two and changes at most two tag slots. An $F$ word increases $|\operatorname{supp}R|$ by at most one. It can add at most three occupied rows, one per compression and one for writing the tag. Each $C_0$ touches only the addressed row. Therefore, just before a word in the exact compressed computation,
\[
    |D|\le2T,\qquad |V(D)|+|\operatorname{supp}R|\le8T,\qquad
    \text{occupancy}\le8T .
\]
These are bounds on the support of the vector. We never measure the records, and we impose no sparsity bound on $S$.

Projection onto the good subspace preserves $D,R,S$ and can increase occupancy only inside $Z(R)=V(D)\cup\operatorname{supp}R$. Outside this set it just removes star components, commuting with the joint blank test. Hence a projected exact prefix has occupancy at most $16T$. We project only to estimate a local error. The next word starts from the exact compressed prefix.

In any outer block reached within a $G$ call, the base has at most $2T+1$ edges, and $|\operatorname{supp}R|\le4T+2$. Even an extension absent from the input therefore has at most $4B$ edges and $|V(D)|+|\operatorname{supp}R|\le12B$. A good projection within the call gives occupancy at most $16T+2+12B\le30B$. One more projection in the adjoint estimate of Lemma~\ref{lem:outer} increases this to at most $42B$. We allow $64B$ in the auxiliary counting estimate. By Lemma~\ref{lem:split} and \eqref{eq:range}, the cost of a minimum-norm lift in all these blocks is at most
\begin{equation}\label{eq:kappa}
       \kappa=(1-4Bp\nu)^{-1/2}\le1.01 .
\end{equation}
These estimates remain valid when $p$ is a common upper bound for the local copy counts plus one across many serials.

\section{How queries change the good subspace}\label{sec:transitions}

\subsection{A forward query on the whole coefficient space}\label{sec:hidden-forward}

A forward lookup specifies a position $h$. Its row is hidden. The physical hit for $h$ is slightly outside the no-star space. We first move it into that space while maintaining orthogonality to every prescribed mode. We will restore the exact logical bin by a second rotation on root coefficients.

\begin{lemma}[Forward queries]\label{lem:forward}
Under \eqref{eq:range} put $Q=100B$. Let $\xi$ be a good projection of an exact prefix as in Section~\ref{sec:budget}. The compressed forward word admits a unitary extension $U_F$ with
\begin{equation}\label{eq:fbound}
              \norm{(I-P)U_F\xi}\le14\sqrt{Q/M}\,\norm{\xi}.
\end{equation}
The estimate holds for arbitrary entangled workspace and coherent address controls.
\end{lemma}
\begin{proof}
Fix $h$, the phase frequency $t$ and the unchanged outer forest $D$. Work in the direct sum over \emph{all} $R,S$ and put $x=a(h)$, $\rho=\sqrt{Q/M}$. On the input each of $|Z(R)|$, $|\operatorname{supp}R|$ and the occupancy is at most $Q$. We have $M\ge64Q$.

\paragraph{The exact extension.}
The transformed blank and hit in a position register are
\[
 b_0=A\ket\bot=\ket{\omega_0^h},\qquad
 e=A\ket h=\ket h+M^{-1/2}(\ket\star-b_0).
\]
The symbols $b_0,e$ denote orthonormal vectors. On a fixed set of spectator positions in $\operatorname{span}\{b_0,e\}^\perp$, let $C_h$ exchange the all-$b_0$ vector on the remaining positions with the uniform single insertion of $e$ there. It fixes the complement, acts as identity if no position is available, and is tensored with identity on all spectator values and tags. This extends the forward compression on partial injections to arbitrary row tensors.

Between the two compressions, on a unique hit at row $r$ add $r$ and $\tau_r$ to the response and perform \eqref{eq:update}. With zero or multiple hits act as identity. This is unitary because the hit pattern is unchanged and the label translation is invertible at each fixed $r$. On valid records this word $U_F$ is exactly the compressed load, response and erasure of Section~\ref{sec:records}. It includes row zero and writes the tag even for $t=0$. We prove the estimate for addition. Negating the accessible targets before and after the word gives subtraction.

\paragraph{Rotating the physical hit.}
Put $a=\sqrt{1-1/M}$,
\[
 e'=(\ket h-M^{-1/2}b_0)/a,\qquad
 E'_r=(\ket{e'}\bra{e'})_r\otimes I_{\tau_r},\qquad
 e=a e'+M^{-1/2}\ket\star.
\]
Let $V$ be the product over rows of plane rotations from $e$ to $e'$ in the plane of $e'$ and $\ket\star$. It fixes $b_0$. The word $F'=V U_F V^\dagger$ uses primed tests and preserves the no-star subspace. In the primed compression the star is a spectator direction. The response does not act on position registers.

Compressing either $V$ or $V^\dagger$ to the no-star space gives the product of $I+(a-1)E'_r$ there. It is $a^j$ on exactly $j$ primed hits. On any no-star vector of occupancy at most $l$ we have $j\le l$. Thus either rotation differs from identity on such inputs by at most $\sqrt{2l/[M(1+a)]}$ in operator norm, using $1-a^j\le j(1-a)$. Each compression couples the all-blank position vector on its active rows only to single insertions. With tag modes and spectator directions fixed it adds at most one occupied row. The reply changes only the unique hit row, so the primed word increases occupancy by at most three. Comparing $V^\dagger F' V$ with $F'$ on $\xi$ therefore costs at most
\[
 \sqrt{2/(1+a)}\,(1+\sqrt{1+3/Q})\,\rho\norm\xi<2.1\rho\norm\xi.
\]

\paragraph{Restricting the two compressions.}
Omit $Z(R)$ from the eligible set for each primed insertion and renormalize, using the current $R$ separately before and after the response. The new exchange fixes a hit inside $Z(R)$. If no position remains, take identity. Equivalently the new compression is
\[
             I+(C'_{\rm out}-I)\prod_{r\in Z(R)}(I-E'_r),
\]
where $C'_{\rm out}$ acts only on the rows outside $Z(R)$. On the exact primed prefixes, occupancy is at most $Q+3$ and $|Z(R)|\le Q+1$. Every fixed spectator occupies a row. Thus at most the fraction $r_*=(Q+1)/(M-Q-3)$ is omitted. In a fixed spectator sector let $A_0$ be the active rows and $\ket{1_A}$ the uniform insertion over $A$. The cutoff guarantees $A_0\setminus Z(R)\ne\varnothing$. The two reflection normals are $(\ket{0}-\ket{1_A})/\sqrt2$ for $A=A_0,A_0\setminus Z(R)$, where $\ket0$ denotes the common all-blank vector on the active rows. Their inner product is at least $(1+\sqrt{1-r_*})/2$. By the norm formula for the difference of rank-one projections, each change costs at most $2\sqrt{r_*}<2.1\rho$. Telescoping from the exact primed prefixes costs at most $4.2\rho\norm\xi$ in total. Call the modified word $F_0$.

\paragraph{Exact action before imposing the histogram.}
Use the unrestricted domain of $\Lambda$ from Lemma~\ref{lem:split}, summed over all $R,S$. We construct a unitary $U_0$ satisfying
\begin{equation}\label{eq:whole}
                            F_0\Lambda=\Lambda U_0 .
\end{equation}
For a charged tree, test $e'$ only at the coefficient root. A physical primed hit vanishes on every charged nonroot, and at a root $r$ we have $E'_rD_r=D_rE'_r=E'_r$. In a neutral tree use the physical primed tests. They preserve its one-deviation space since a hit is orthogonal to every pin. Write $\widehat E_r$ for the corresponding coefficient test, zero on charged nonroot blocks, and $\Lambda_R$ for synthesis at fixed $R$. The tests commute and
\[
        E'_r\Lambda_R=\Lambda_R\widehat E_r,\qquad
        \Lambda_R=I_{Z(R)^c}\otimes\Lambda_{R,Z(R)} .
\]
The second identity holds because outside $Z(R)$ all rows are free neutral singletons. The outside compression, conditioned on no internal hits, therefore satisfies the required relation before and after the reply.

For the intervening reply, a unique hit at $r$ forces the following form in its component. The free position factor at $r$ is $e'$, with arbitrary tag and auxiliary registers. In a charged tree the root must be $r$. In a neutral tree all other vertices must be pinned toward $r$. Every other component has zero hits. Put
\[
                  R'=R+t e_r,\qquad S'=S-t e_x .
\]
The pins away from $r$ depend only on cut sums on the sides away from $r$ and are unchanged. Let $\mathcal K_{\rm rest}$ be the zero-hit coefficient space of the other trees and $\mathcal W$ the accessible workspace at the fixed controls. Omitting the unchanged pins and the fixed position vector $e'$, the unique-hit sector on \emph{both} sides of this translation is
\[
                    \mathcal H_{\tau_r}\otimes\mathcal K_{\rm rest}\otimes\mathcal W ,
\]
where $\mathcal H_{\tau_r}$ is the full tag space at $r$. Indeed $e'$ is orthogonal to every pin. On a charged side the root projector fixes $e'$ tensored with any tag. On a neutral side this is exactly a deviation at $r$ with all other vertices pinned. Thus the identification persists when the charge becomes zero or leaves zero.

Apply the row and tag response to the tag and workspace factors. The synthesis of all other components is unchanged, so the equality for the reply holds even on the kernel of $\Lambda$. For each $r$ the translation is bijective and the inverse subtracts the response and reverses the translation. Different hit locations are orthogonal. Taking the identity on the other hit counts gives a unitary and proves \eqref{eq:whole}.

\paragraph{Restoring the logical bin.}
On each charged root coefficient let $W$ rotate $e'$ to $\ket h$ through angle $\arcsin(1/\sqrt M)$ in the plane of $e',b_0$, fixing the orthogonal complement. The current record and root tuple control this operation. The conjugated word $WU_0W^\dagger$ preserves the allowed coefficient subspace. To see this, insert $W^\dagger W$ between its three factors. The conjugated compressions use the exact $\ket h$ test on charged roots, preserving every bin. For a unique hit, the affected position is $\ket h$ on each charged side of the reply and $e'$ on each neutral side. Rotations on unchanged trees cancel. The contribution to \eqref{eq:allowed} changes by $t e_x$, cancelling the change in $S$, including transitions to or from zero charge. The zero- and multiple-hit tests also preserve the allowed bins. This argument does not require $W$ to preserve $\ker\Lambda$.

\paragraph{Cost of the coefficient rotation.}
Set $D_*=U_0-I$ and let $P_Q$ cut off $|\operatorname{supp}R|$ at $Q$. Both $D_*$ and its adjoint have range in at most one coefficient hit. Indeed the compressions couple only zero and one hit and the reply preserves the hit location. The support size of $R$ changes by at most one. The cutoff commutes with $W$ and with the hit count. Use
\[
 (WU_0W^\dagger-U_0)P_Q
  =(W-I)D_* W^\dagger P_Q+D_*(W^\dagger-I)P_Q.
\]
For the second term take the adjoint and apply Lemma~\ref{lem:rotation} to $P_QD_*^\dagger$. The first term uses at most $Q+1$ charged roots, since each charged tree contains a nonzero mask entry. Neutral tests are commuting spectators. All rotations act as identity on tags. Orthogonal summation over the control sectors gives the same bound with entangled auxiliary registers.

Take the minimum-norm allowed lift $f$ of $\xi$ in each label sector, so $P_Q f=f$ and $\norm f\le\kappa\norm\xi$. Since $\Lambda$ is contractive on its full domain, the distance from $F_0\xi$ to the good vector $\Lambda WU_0W^\dagger f$ is at most
\[
 2\kappa\sqrt3\,(\sqrt{Q+1}+\sqrt Q)\arcsin(1/\sqrt M)\,\norm\xi
 < 7.2\rho\norm\xi .
\]
Here $Q\ge100$, $M\ge64Q$ and $\arcsin(1/\sqrt M)\le1/(a\sqrt M)$. No occupancy cutoff on $f$ is needed. Adding the three costs gives $(2.1+4.2+7.2)\rho<14\rho$ per unit input norm. The unchanged controls give orthogonal blocks, completing the proof.
\end{proof}

\subsection{The conditional inverse query}\label{sec:password}

The reduced query $C_0$ at $(z,t)$ tests $\tau_z=t$ and returns $h_z$ on a hit. Several possible roots can prescribe different modes at $z$. We first change the priority order so that their contributions to the hit test can be bounded without a factor depending on the degree of $z$.

\begin{lemma}[Changing the priority of one row]\label{lem:reorder}
Fix $D,R,S$ in the range of the lift estimate, with lift cost at most $\kappa$ for either order. Let $P^{[z]}$ be the good projection obtained from $P$ by moving $z$ to highest priority, keeping the remaining order. Then
\[
 \max\big\{\norm{(I-P^{[z]})P}_{\op},\,
             \norm{(I-P)P^{[z]}}_{\op}\big\}
                  \le \kappa\sqrt{2p\nu}.
\]
\end{lemma}
\begin{proof}
Only a charged tree containing $z$ needs consideration. For adjacent $u,v$ in this tree, let $F_{u,v}$ project onto the mode prescribed at $u$ when the root lies toward $v$. At a fixed $u$ these modes have distinct $\tau$ frequencies and the same $h$ factor. Thus for any set $J$ of neighbors,
\begin{equation}\label{eq:commonpin}
  \sum_{v\in J} F_{u,v}
   \preceq \ket{\omega_0^h}\bra{\omega_0^h}\otimes I_\tau.
\end{equation}
On coefficients supported on at most $p$ bins of $h$, the projection on the right has norm at most $\sqrt{p\nu}$ by flatness. This holds with arbitrary auxiliary factors.

Use either order as the source and the other as the target. Lift a source vector to minimum-norm coefficients $f$. The only reversed comparisons are those between $z$ and neighbors originally above it. For a root $u$ let $J_u$ consist of neighbors involved in these reversals. Its two root projectors are nested and their difference up to sign is $\sum_{v\in J_u} F_{u,v}$. Hold the other trees in coefficient space and fix their bin labels. The allowed fiber for this tree is unchanged by the order.

On a full fiber, if the source projector is smaller, its image is already allowed in the target. If the target projector is smaller, keep its projected term and reroot each discarded $F_{u,v}$ term at $v$. In that term $u$ has its required mode toward $v$, while $v$ carries its old mode toward $u$. The latter mode survives the target root projector at $v$, since $v$ now has higher priority than $u$. All other pins agree and every bin is allowed. Thus full fibers incur no loss in either direction.

On a restricted fiber use the same coefficient at the same root in the target. By the allowed-bin lemma and \eqref{eq:commonpin} the discrepancy at root $z$ has norm bounded by $\sqrt{p\nu}$ times the corresponding coefficient norm. The same bound holds separately at each affected neighbor $v$. The latter discrepancies are mutually orthogonal since their pins at $z$ point toward distinct $v$. Sum squares over the other bin labels before synthesizing the other trees, whose synthesis is contractive on the whole coefficient space. The two groups of discrepancies, at $z$ and at its neighbors, have orthogonal coefficient domains. Cauchy--Schwarz bounds their combined norm by $\sqrt{2p\nu}\,\norm f$. The lift cost proves the assertion. Appendix~\ref{sec:angles} computes the exact angles on a single fixed fiber.
\end{proof}

\begin{lemma}[Conditional inverse query]\label{lem:password}
Assume \eqref{eq:range} and let $Q=20B$. On a good input $\xi$ with at most $Q$ occupied inverse slots and $|D|\le4B$, the compressed $C_0$ XOR $U_C$ satisfies
\[
 \norm{(I-P)U_C\xi}
 \le \left(8\sqrt{Q/M}+2\kappa\sqrt{2p\nu}
                             +2/\sqrt q\right)\norm\xi .
\]
The bound applies to coherent addresses and arbitrary entangled workspace.
\end{lemma}
\begin{proof}
Fix the address $(z,t)$ and $D,R,S$. By Section~\ref{sec:slots}, replacing both inverse compressions at $z$ by the full swap $A$ costs at most $8\sqrt{Q/M}$ on this input. In transformed coordinates the resulting unitary $U$ acts on the no-star space by the classical response controlled by $(h_z,\tau_z)$. Factor out the known response to a miss, which acts only on workspace and commutes with both projections. We can therefore assume $U-I$ vanishes unless $\tau_z=t$. We make this replacement before changing priorities, so no occupancy bound is needed on the reordered vector.

Work first with $P^{[z]}$. In a charged tree, the slice rooted at $z$ has unrestricted root projector $I$ on the no-star space. Since $U$ is diagonal in the slot controls, it preserves every $h$ bin there and leaves all nonroots unchanged. On every other root slice the slot at $z$ is a prescribed mode. Group these slices by the first neighbor $v$ from $z$ toward the root. The groups remain orthogonal even with the slot at $z$ omitted. Indeed, at $v$ a root in another branch prescribes the mode toward $z$. A root at $v$ excludes this mode because $z$ has highest priority, and a root farther down the branch prescribes a distinct mode at $v$. Thus the hit projector $\ket t\bra t$ on $\tau_z$ has norm $1/\sqrt q$ on the sum of the non-$z$ slices, by flatness on each group and orthogonality on the other slots. Replacing $U$ by identity on this sum costs at most $2/\sqrt q$ in operator norm.

In a neutral tree use its orthogonal decomposition into the span free at $z$ with all other slots pinned, and the spaces with a single perpendicular deviation away from $z$. The first span is preserved. The second sum has a common prescribed mode at $z$ and obeys the same hit estimate. These arguments include isolated rows. Hence
\[
                 \norm{(I-P^{[z]})U P^{[z]}}_{\op}\le 2/\sqrt q .
\]
Insert $P^{[z]}$ before and after $U$, bounding the two discarded terms by Lemma~\ref{lem:reorder} in the two directions and using unitarity. Restoring the inverse comparison gives the claimed estimate. The fixed controls are unchanged, so the blocks sum orthogonally.
\end{proof}

\subsection{A fresh leaf in both directions}\label{sec:leaf}

\begin{lemma}[Adding and deleting a leaf]\label{lem:leaf}
Fix $S,R$ and a base forest with database $D^{(0)}$. Append an edge $e$ at a row $u$ to a row $r$ outside $V(D^{(0)})\cup\operatorname{supp}R\cup\{u\}$, giving $D^{(1)}$. Use superscripts to distinguish database versions from vertex-indexed root projections. Let $P_i$ denote the good projection for version $i$ on the same inner slot space. Put $Q_r=\ket{\omega_0}\bra{\omega_0}$ on the new leaf and
\[
                 \kappa_i=\left(1-p\nu |E(\mathcal T(D^{(i)}))|\right)^{-1/2}.
\]
For $c<q$ and positive denominators,
\begin{equation}\label{eq:leaf}
 \norm{(I-P_1)Q_rP_0}_{\op}\le \kappa_0\sqrt{p\nu},\qquad
 \norm{(I-P_0)Q_rP_1}_{\op}\le \kappa_1\sqrt{2p\nu}.
\end{equation}
\end{lemma}
\begin{proof}
On the base side $r$ is an unmarked isolated row, so $Q_r$ commutes with $P_0$. On addition we can first project $r$ to the blank and then take a coefficient representative of norm at most $\kappa_0$ times the input norm, leaving this isolated factor fixed. For deletion we take the representative with cost $\kappa_1$ before applying $Q_r$. We never assume that $Q_r$ commutes with $P_1$.

In a neutral component a leaf is appended with zero flow. On deletion, if $r$ is a nonroot its mode is the blank. If it is the root, the remaining tree has zero charge, so the edge flow is zero and we may reroot at $u$. The unchanged neutral span contains every resulting vector.

Suppose now the component of $u$ is charged with charge $A_C$. The mode at $r$ pointing toward $u$ is $\omega_0$ because all the charge is on the $u$ side. At $u$ the added direction pointing toward $r$ is
\[
          w=W_u^0+A_C y_{e,u},\qquad F_w=\ket{\omega_w}\bra{\omega_w}.
\]
All preexisting directions at old vertices are unchanged because the new leaf is unmarked. If $u\succ r$ the old root projections are unchanged and a coefficient rooted at $r$ is killed on contraction by $Q_r$. Both transitions then have zero leakage.

Consider $r\succ u$. The new root projections satisfy
\begin{equation}\label{eq:localchange}
          D_r^{(1)}=I,\qquad D_u^{(1)}=D_u^{(0)}-F_w,
                   \qquad D_u^{(0)}\ket{\omega_w}=\ket{\omega_w}.
\end{equation}
Other old root choices in this tree, apart from $u$, pass unchanged by taking zero flow. In the following comparisons, any root choice and bin in other trees is held in coefficient space until the indicated contractions are performed.

\textit{Addition.}
For a coefficient rooted at $u$ the newly projected vector accounts for the $D_u^{(1)}$ part. The remaining $F_w$ part has the prescribed vector at $u$ for a new root $r$ and a blank at $r$. All other nonroots in the changed tree already point toward $r$. If the allowed fiber at this position is full then the blank is an allowed root vector at $r$ by \eqref{eq:localchange}. Hence only restricted fibers have to be bounded.

\textit{Deletion.}
Two slices can contribute. If the extended root is $u$, the leaf is a blank but $D_u^{(1)}$ differs from the old projection. Replacing it by $D_u^{(0)}$ yields a legal term and leaves a correction $-F_w$. If the extended root is $r$, then $\delta_{e,u}=A_C$ and contraction there leaves the prescribed vector $\ket{\omega_w}$ at $u$, with all remaining nonroots pointing toward $u$. For both slices the resulting direction at $u$ is legal on full fibers, by the last identity of \eqref{eq:localchange}.

\textit{Restricted fibers.}
For fixed other labels $X_-$ each restricted fiber permits at most $p=c+1$ bins by Lemma~\ref{lem:fiber}. Contraction of the coefficient at $u$ against $\bra{\omega_w}$ or at $r$ against $\bra{\omega_0}$ costs at most $\sqrt{p\nu}$ in norm. The exact norm on a nonempty restricted fiber is $\sqrt{\sum_{x\ {\rm permitted}} K_x/M}$, also with auxiliary registers. More explicitly, let $F(X_-)$ be the permitted set, and $\mathcal N$ the orthogonal projector in coefficient space selecting the nonfull fibers. If $T_v$ contracts the changed root with a unit mode $v$, then
\[
  \norm{T_v\mathcal N f}^2
      \le\sum_{X_-:\, F(X_-)\ne[N]}
             \left(\sum_{x\in F(X_-)} K_x/M\right)\norm{f_{X_-}}^2
      \le p\nu\norm f^2 .
\]
Here $v$ is the appropriate Fourier mode $\omega_w$ or $\omega_0$. The changed tree contributes a fixed unit tensor after the contraction. The unchanged components are synthesized by the same contraction of Lemma~\ref{lem:split} on their unrestricted coefficient domain. Thus there is no sum of norms over other root tuples or bins. In the deletion direction the two slices have orthogonal coefficient domains, though their images may add. Cauchy--Schwarz gives the factor $\sqrt2$ before the lift cost. This proves both bounds.
\end{proof}

\paragraph{Why the second deletion term matters.}
Take one edge with $r\succ u$, $R_u=A_C\ne0$, $R_r=0$, all other charges zero, $S=-A_C e_x$ and $c=0$. Write $\rho=K_x/M$. The base projection on $u$ is $P_x$. Put $a=P_x\omega_w/\sqrt\rho$. The normalized extended state rooted at $u$ obtained from $a$ has $u$-factor $(I-F_w)a/\sqrt{1-\rho}$ and a blank at $r$. After deletion its component outside the base has norm $\sqrt\rho$. The state rooted at $r$ with $r$-factor $P_x\omega_0/\sqrt\rho$ contributes $\sqrt{\rho(1-\rho)}$ in the same output direction up to sign. The inputs are orthogonal. Directions in the two bins perpendicular to these choices give zero leakage. The exact deletion norm is therefore $\sqrt{2\rho-\rho^2}$. Counting only the slice rooted at the removed vertex misses the first term.

\subsection{Outer compression in either direction}

\begin{lemma}[Outer query]\label{lem:outer}
Assume \eqref{eq:range}. Consider an outer compression at an address $u$. In each active block at fixed $R,S$, require that the base record $D_0$ and \emph{every} one-edge extension $D$ in that block satisfy
\[
               |D|\le4B,\qquad |V(D)|+|\operatorname{supp}R|\le12B
\]
with $D=D_0$ included. For a good input $\xi$ supported on at most $30B$ occupied rows,
\[
                 \norm{(I-P)C_u\xi}\le\sqrt2(\kappa\sqrt2\,d+9\gamma)\norm\xi .
\]
This applies in either direction. On a projected exact prefix, Section~\ref{sec:budget} ensures these conditions at the two compression steps when estimating the leakage of the entire modular matching word \eqref{eq:CZC}. That leakage is at most $4.5d$ times the input norm.
\end{lemma}
\begin{proof}
Fix $S,R$, the address, its direction and one base database $D_0$ in the compression. If its graph contains a cycle every extension still contains one, so there is no good input in the block. In the other blocks write $\mathcal H$ for the common slot and workspace space. Identify the block with the direct sum of a base copy of $\mathcal H$ and the extension copies, indexed by available opposite ports $w$. Let
\[
 d_0=U-|D_0|,\quad J\xi=d_0^{-1/2}\sum_w\ket w\xi,\qquad
 C_u=\begin{pmatrix}0&J^\dagger\\J&I-JJ^\dagger\end{pmatrix}.
\]
The good projection is $P_0\oplus P_+$ with $P_+=\bigoplus_w P_w$ at the extensions. The use of $J$ here is local to this proof.

Let $z$ be the row of the queried port $u$. The other row $r$ is fresh if $r\notin V(D_0)\cup\operatorname{supp}R\cup\{z\}$ and its slot is a joint blank. The exclusion of $z$ covers loops even when $z$ was isolated. The blank condition is a projection on a quantum register. Set $Q_w=0$ if $r$ is in the excluded set, and $Q_w=Q_r$ of Lemma~\ref{lem:leaf} otherwise.

Set
\[
 X=P_+J-JP_0,\quad
 H=\frac1{\sqrt2}\binom{I}{-J},\quad
 E=HH^\dagger,\qquad C_u=I-2E .
\]
Here $J^\dagger J=H^\dagger H=I$. By Lemma~\ref{lem:leaf}, $Q_w$ commutes with $P_0$, so,
\[
 (P_w-P_0)Q_w=P_w Q_w(I-P_0)-(I-P_w)Q_wP_0 .
\]
The two terms have orthogonal domains and orthogonal ranges. By deletion in adjoint form and by addition, the norm is at most $\kappa\sqrt{2}\,d$. This uses both deletion slices of Lemma~\ref{lem:leaf}. It requires no commutation of $P_w$ with $Q_w$.

The $w$-component of $X\eta$ is $(P_w-P_0)\eta/\sqrt{d_0}$. Split $\eta=Q_w\eta+(I-Q_w)\eta$ for each component. Since $\|P_w-P_0\|\le1$, the complementary term costs at most $9\gamma$ in the normalized stack over $w$. Indeed an input basis vector distinguishing the blank with at most $64B$ occupied rows excludes at most $64B+12B+1\le77B$ rows. Each contributes at most $L$ ports among at least $ML-4B$. This gives $\sqrt{77BL/(ML-4B)}\le9\gamma$. Consequently on that cutoff,
\[
 \|X\eta\|\le b_*\|\eta\|,\quad b_*=\kappa\sqrt2\,d+9\gamma,\qquad
 PH-HP_0=\frac1{\sqrt2}\binom0{-X}.
\]
In particular $(I-E)PH$ costs at most $b_*/\sqrt2$. The maps $H,H^\dagger,E$ preserve the occupancy cutoff because they act only on the outer records.

For a vector $v$ with occupancy at most $30B$, the vector $y=EP(I-E)v$ has occupancy at most $42B$. For $y\ne0$, take the inner product with $y/\|y\|$. Moving the operator to this test vector allows us to use the bound on $(I-E)PE$ at the enlarged cutoff. This gives $\|y\|\le(b_*/\sqrt2)\|(I-E)v\|$. Also $\|(I-E)PEv\|\le(b_*/\sqrt2)\|Ev\|$. These outputs are orthogonal, so $\|[P,E]v\|\le(b_*/\sqrt2)\|v\|$. Since $C_u=I-2E$, one compression leaks at most $\sqrt2 b_*$ on good inputs. The update between the two compressions preserves the good space by \eqref{eq:shift} and the edge update in Section~\ref{sec:good}. After projecting the intermediate state to estimate the next error, the second good input has occupancy at most $16T+2+12B\le30B$. An entire $G$ word therefore costs at most
\begin{equation}\label{eq:gconstant}
                 4\kappa d+18\sqrt2\,\gamma<4.5d .
\end{equation}
\end{proof}

\paragraph{Why the record bounds matter.}
Occupancy alone cannot control this compression. Take $c=0$, $R=S=0$ and a record whose edges form a spanning path on all rows. Such a record uses a distinct port at each incidence. With every row in the joint blank, the tree is neutral and the vector is good with zero occupancy. Compress at an unused port. Every extension creates a cycle, including a possible loop or parallel edge, so the leakage has norm one on this unit vector. This example has $M-1$ edges and is excluded by the hypotheses above.

\section{Joint acceptance and the cost of verification access}\label{sec:terminal}

\subsection{Joint acceptance of the extra note}

\begin{lemma}[Terminal contraction]\label{lem:terminal}
Assume \eqref{eq:range}. On the good subspace supported on records with $|D|\le4B$, the joint accepting contraction has operator norm at most
\[
            \kappa\sqrt{1-(1-1/N)^p}\le 2\sqrt{p/N}.
\]
When $D$ is empty one can replace $\kappa$ by one. These bounds allow arbitrary auxiliary space.
\end{lemma}
\begin{proof}
Apply $\bra{\psi_s}^{\otimes p}$ to the selected output registers controlled by $s$, keeping the hidden registers. The squared norm is the required probability. For fixed $D,R$, use the minimum-norm representatives of Lemma~\ref{lem:split} on each $S$ sector. This costs at most $\kappa$ in norm by \eqref{eq:kappa}, and one with no edges. Since $\Lambda$ is independent of $S$, the joint test can be applied to these coefficients before synthesizing by the contraction $\Lambda$. The outgoing coefficients need not satisfy any histogram constraint.

We apply the negative-coordinate count of Hao et al.~\cite[Lemma~4.5]{hao} to the corrected histogram. Fix a tuple of roots and preprojection bins $X$. Write $L(X)=\sum_C A_C e_{x_C}$ over the charged trees. For an ordered output tuple $\mathbf y\in[N]^p$, contraction changes $S$ to $S'=S-m(\mathbf y)$ and contributes $N^{-p/2}$. For a fixed output row $S'$, nonzero columns must satisfy
\begin{equation}\label{eq:difference}
        S'+L(X)=\mathbf m-m(\mathbf y)\quad\text{in }\F_q^N,\qquad \mathbf m\in\mathcal M_c .
\end{equation}
Every coordinate of the integer difference lies in $[-p,c]$, an interval of width $p+c<q$. Thus in a nonempty row the field vector has a unique lift in this box. Its integer coordinates sum to $c-p=-1$. Fix any strictly negative coordinate of this lift. Every contributing tuple contains it, including tuples with repetitions. There are at most $N^p-(N-1)^p$ such tuples, each determining $S$ uniquely. Different rows use disjoint columns since $(S,\mathbf y)$ determines $S'$. Consequently the squared norm on coefficients is at most
\[
                     1-(1-1/N)^p\le p/N.
\]
This is a direct sum over the preprojection labels and tensors with identity on unused factors. Apply the synthesis contraction and the lift estimate.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{th:main}]
Correctness follows from \eqref{eq:block} and its amplification. For the upper bound work under \eqref{eq:range}. Use the comparison \eqref{eq:transfer} in Section~\ref{sec:reduction}. Let $\xi_i$ be the normalized joint state just before conditional XOR or modular call $U_i$ in the exact compressed experiment. The algorithm has no access to the records. Its free operations commute with $P$. The elementary recurrence
\[
             \norm{(I-P)U_i\xi_i}
    \le \norm{(I-P)\xi_i}+\norm{(I-P)U_iP\xi_i}
\]
uses the exact unitary on the first term. The second term uses only a projection of an exact prefix. No comparison state from the previous call is propagated.

The projected inputs satisfy the bounds of Section~\ref{sec:budget}. Using $\kappa\le1.01$, $\gamma<d/62$ and $q>512N$, the leakage bounds for a unit input are
\[
\begin{array}{lll}
 F & 14\sqrt{100B/M}=140\gamma<2.3d & \text{(Lemma~\ref{lem:forward})},\\
 C_0 & 8\sqrt{20}\,\gamma+2\kappa\sqrt2\,d+2/\sqrt q<3.6d
       & \text{(Lemma~\ref{lem:password})},\\
 G & 4\kappa d+18\sqrt2\,\gamma<4.5d & \text{(Lemma~\ref{lem:outer})}.
\end{array}
\]
In each public slot there are two conditional XORs and two middle modular calls. Within each middle call the $F$ and $G$ branches have orthogonal type controls, so we take the larger cost. Starting in the good subspace gives
\begin{equation}\label{eq:leak}
        \norm{(I-P)\xi_{\rm fin}}\le2T(3.6+4.5)d=16.2Td.
\end{equation}
Apply Lemma~\ref{lem:terminal} on the good component and contractivity on its complement. Restoring the comparison by \eqref{eq:transfer} yields
\begin{equation}\label{eq:ledger}
       \sqrt{P_{\rm real}}\le 2d+16.2Td+2.7T/\sqrt N\le22(T+1)d .
\end{equation}
Squaring gives coefficient $484$ in the range \eqref{eq:range}. The trivial bound outside it gives the uniform coefficient $512$ in \eqref{eq:concrete}.

The lower bound follows from Section~\ref{sec:limit} with $v=18$, since $2\pi^2v^2=648\pi^2$. This proves \eqref{eq:concrete}. For any fixed cap $v\ge18$, this same distribution belongs to $\mathfrak S_{n,v}$ and supplies the upper bound in \eqref{eq:minimax}.
\end{proof}

\paragraph{Zero queries.}
In fact for $p+c<q$ the optimum at zero queries lies between $p/(N+c)$ and $1-(1-1/N)^p$. The initial histogram and the terminal count alone give the latter inequality. These bounds agree to relative error $o(1)$ when $p=o(N)$. For $c=0$ both equal $1/N$. The argument uses integer multiplicities. Recording only their parities would allow repeated coordinates to disappear from the difference.

\subsection{Three interfaces for the same phase states}\label{sec:interfaces}

We can now compare the table of Section~\ref{sec:construction} with two abstract reflection oracles without changing the distribution of the notes. We use the angle argument of Section~\ref{sec:haar} with a different initial subspace.

\begin{cor}[Phase states under three interfaces]\label{cor:interfaces}
Draw the note as in \eqref{eq:note} and let $p=c+1\le N$. Write $P_{\rm dir}(t)$, $P_{\pm}(t)$ and $P_{\rm tab}(t)$ for the respective optimal mean probabilities of $p$ joint acceptances with $c$ inputs and at most $t$ queries. The first interface offers a controlled choice of identity or $R_s$. The second also allows $\overline R_s$ in the same coherent choice. These two interfaces give no other information about $s$. The third offers Boolean access to the whole verification table, averaging also over the remaining setup data.

Let $G_*(x)=\sin^2(\min\{\pi/2,x\})$ for $x\ge0$, and put
\[
\begin{aligned}
 \varphi&=\arcsin(1/\sqrt N),&
 \theta&=\arcsin\sqrt{p/(N+c)},\\
 \eta&=\arcsin\sqrt{1-(1-1/N)^p},&
 \vartheta&=\arcsin\sqrt{p/N}.
\end{aligned}
\]
Then
\begin{equation}\label{eq:interfaces}
\begin{aligned}
 \max\{p/(N+c),G_*((2t+1)\varphi)\}
      &\le P_{\rm dir}(t)\le G_*(\eta+2t\varphi),\\
 G_*((2t+1)\theta)&\le P_{\pm}(t)\le G_*(\eta+2t\vartheta),\\
 P_{\pm}(\lfloor t/36\rfloor)&\le P_{\rm tab}(t)
              \le\min\{1,512p(t+1)^2/N\}.
\end{aligned}
\end{equation}
For $p=o(N)$ and fixed $0<\gamma\le1$, let $T_i(\gamma)$ be the least budget for mean success at least $\gamma$ under interface $i$. With $a_\gamma=\tfrac12\arcsin\sqrt\gamma$ we have
\[
\begin{aligned}
 T_{\rm dir}(\gamma)&=(a_\gamma+o(1))\sqrt N,\\
 T_{\pm}(\gamma)&=(a_\gamma+o(1))\sqrt{N/p},\\
 T_{\rm tab}(\gamma)&=\Theta_\gamma(\sqrt{N/p}).
\end{aligned}
\]
\end{cor}

\begin{proof}
\textit{Compression of the two tests.}
Following the Fourier description of Hao et al.~\cite[Sections~4.1--4.3]{hao}, work in the space of vector-valued functions of uniform $s$. Let $\Pi$ project onto the positive Fourier characters with frequency $S\in\mathcal M_c$, with identity on the algorithm registers. Initial amplitudes belong to this subspace. Free operations preserve it.

On a column with query index $j$ and frequency $S$, the direct accepting projector has amplitude $1/N$ at each $(i,S+e_i-e_j)$. Group columns by $w=S-e_j$. The compression to $\Pi$ in a nonempty block is the all-ones matrix on the surviving indices divided by $N$. If $w$ is nonnegative, every $i$ survives. Otherwise $w$ has just one negative coordinate, and only its index survives. The possible nonzero eigenvalues are $1$ and $1/N$.

For the conjugate test the shift is $-e_i+e_j$. Now group by $w=S+e_j$, a histogram of mass $p$. Precisely the indices in $\operatorname{supp}w$ survive, so the nonzero eigenvalue is $|\operatorname{supp}w|/N\le p/N$. The inequality $q>p+c$ makes both integer descriptions unambiguous.

For a test projector $A$ let $D=\Pi A\Pi$ on the subspace. The squared leakage norm under reflection is $4\norm{D-D^2}_{\op}$, as in Theorem~\ref{th:haar}. A direct reflection increases the angle to the subspace by at most $2\varphi$. The conjugate bound is $2\vartheta$ since $x(1-x)$ is increasing up to $1/2$ when $p/N\le1/2$, and $2\vartheta\ge\pi/2$ otherwise. A controlled choice takes the larger cost.

\textit{Final angle.}
In the absence of extra records, the row argument in Lemma~\ref{lem:terminal} applies whenever $p+c<q$. In fact the restriction of the accepting contraction to $\Pi$ has norm exactly $\sin\eta$. The row with outgoing label $-e_k$ attains the upper bound since every tuple $\mathbf y$ containing $k$ contributes with input label $m(\mathbf y)-e_k$. This norm is taken over the full subspace and gives only an upper bound on zero-query success. The angle between $\Pi$ and the accepting subspace is thus $\pi/2-\eta$. Summing the query angles gives the first two upper bounds of \eqref{eq:interfaces}.

\textit{Lower bounds and simulation.}
The universal cloner gives $p/(N+c)$ without queries. Keeping the originals and amplifying from a maximally entangled pair gives the other direct lower bound as in Proposition~\ref{prop:direct}. The conjugate strategy of Theorem~\ref{th:limit} gives the second lower bound. Both strategies allow the exact attenuation of Section~\ref{sec:limit}.

For a coherent choice among the two reflections and identity, run the verifier on the direct and inactive branches, and its conjugate on the conjugate branch. The branches share all eighteen real oracle gates. Only the known gates depend on the choice. Flip the phase on acceptance in the active branches and reverse the circuit. The clean reflection identity in Section~\ref{sec:limit} restores the workspace and implements the chosen operation with at most thirty-six Boolean queries. The opposite bound for the table follows from Theorem~\ref{th:main}.

Finally put $b_\gamma=\arcsin\sqrt\gamma$. For sufficiently large $N$ with $p=o(N)$, inversion gives
\[
\begin{aligned}
 \frac{b_\gamma-\eta}{2\varphi}
 &\le T_{\rm dir}(\gamma)\le\left\lceil\frac{b_\gamma-\varphi}{2\varphi}\right\rceil,\\
 \frac{b_\gamma-\eta}{2\vartheta}
 &\le T_{\pm}(\gamma)\le\left\lceil\frac{b_\gamma-\theta}{2\theta}\right\rceil,\\
 \sqrt{\frac{\gamma N}{512p}}-1
 &\le T_{\rm tab}(\gamma)\le36T_{\pm}(\gamma).
\end{aligned}
\]
Use $\eta=o(1)$, $\theta,\vartheta\sim\sqrt{p/N}$ and $\varphi\sim1/\sqrt N$. These inequalities include $\gamma=1$.
\end{proof}

\section{General verification without a spectral gap}\label{sec:general}

We prove Theorem~\ref{main:general}. Throughout this section $F$ denotes the one-note acceptance effect. The only property of the table construction we use is Theorem~\ref{th:main}. For $0\le F\le I$ let
\[
 h=\bra\psi F\ket\psi,\qquad
 H=\{i:\lambda_i\ge1/4\},\quad G=\{i:\lambda_i\ge1/8\},\quad r_F=|H|,
\]
where $F\ket{u_i}=\lambda_i\ket{u_i}$ in an orthonormal basis. The sets may be unknown. Eigenvalues in $[1/8,1/4)$ are allowed with arbitrary multiplicity.

\subsection{The universal bound}

We give a single strategy, independent of $h$ and the spectrum, that on every instance with $h\ge1/3$ achieves joint acceptance at least
\begin{equation}\label{eq:uniform-general}
 \Omega\!\left(h^c\min\!\left\{1,\frac{(r_F+c)(1+T/v)^2}{N}\right\}\right).
\end{equation}
All constants in this bound are absolute. The strategy needs the public circuit, its query budget $v\ge1$ and the $c$ input registers. A direct estimate based on the distance from a rank-one projection would accumulate error throughout amplification. We instead improve the accuracy of a test as amplification proceeds, following H{\o}yer, Mosca and de Wolf~\cite{hmw}. Two issues are specific to this application. The modes to be amplified are unknown, and a fresh supply of inputs is unavailable after a failed attempt.

\paragraph{A filter with a clean successful branch.}
For every $j\ge0$ put
\[
 n_j=128(j+6),\qquad
 f_j(x)=\Pr[{\rm Bin}(n_j,x)\ge 3n_j/16],\qquad
 \delta_j=2^{-j-5}.
\]
The binomial tail bound gives $1-f_j(x)\le\delta_j$ for $x\ge1/4$ and $f_j(x)\le\delta_j$ for $x\le1/8$, since $\exp(-n_j/128)\le\delta_j$. We need the operator $f_j(\overline F)$ as a successful \emph{amplitude}. We describe the circuit to account for both the eigenvectors and the auxiliary registers.

Write $F=E^\dagger U^\dagger Q U E$ as in Section~\ref{sec:limit}, where $E$ appends zero registers. With $P=EE^\dagger$ put
\[
 W=(2P-I)\overline U^\dagger(2Q-I)\overline U,\qquad
 X=(2I+W+W^\dagger)/4.
\]
Then $XE=E\overline F$ by expansion. A Hadamard test on $W$ has branch operators $(I\pm W)/2$, with effects $X,I-X$. These operators and their adjoints all commute. Thus $n_j$ coherent trials on the same register with fresh control bits, marking the threshold number of plus outcomes, have total passing effect $f_j(X)$. Copy the threshold bit and reverse the trials. Require the copy to indicate passage and all trial and verifier work registers to be clean. The resulting block is exactly $E^\dagger f_j(X)E=f_j(\overline F)$. This is an in-place amplification calculation in the spirit of~\cite{mw,nwz}. Each controlled $W$ costs at most $2v$ queries, since the verifier calls can run unconditionally while the two known reflections are controlled. The filter and its clean flag therefore cost at most $4n_jv$ queries. All operations up to the flag test are unitary.

\paragraph{Amplification on the entire input space.}
Write $\ket{\mathbf m}$ for a normalized occupation vector in $\mathcal S_c$ in the eigenbasis of $F$. This is a basis for analysis only. By invariance of the entangled pair under a basis change and its conjugate, the isometry in \eqref{eq:cloner} is
\begin{equation}\label{eq:general-modes}
 V\ket{\mathbf m}=\sum_i \sqrt{\mu_i(\mathbf m)}
       \ket{\mathbf m+\mathbf e_i}\ket{\overline{u_i}},
 \qquad \mu_i(\mathbf m)=\frac{1+m_i}{N+c}.
\end{equation}
The pairs on the right are orthonormal as $(\mathbf m,i)$ varies. This is where retaining the environment matters.

Let $A_0$ apply $V$ and then filter the environment at level zero. We use $A_j$ for the isometry on the whole clean input space and implement it by a unitary with extra registers. Let $\Pi_j$ select its successful branch. To make $A_{j+1}$, first run $A_j$, then apply
\[
            (2A_jA_j^\dagger-I)(I-2\Pi_j),
\]
and finally apply filter $j+1$ on the environment. Require both flags for the new successful branch. The new filter can act on all branches while leaving the previous flag registers unchanged. The image reflection uses the inverse circuit, reflection about $\mathcal S_c$ with clean ancillas, and the forward circuit. It uses no measurement of the unknown input state.

Omitting fixed success registers, define coefficients $z_{j,i}(\mathbf m)$ by expanding $\Pi_j A_j\ket{\mathbf m}$ in the pairs of \eqref{eq:general-modes}. Put $s_j(\mathbf m)=\sum_i|z_{j,i}(\mathbf m)|^2$. Inductively $A_j^\dagger\Pi_j A_j$ is diagonal in $\mathbf m$ with entries $s_j(\mathbf m)$, and, suppressing $\mathbf m$,
\begin{equation}\label{eq:general-recur}
 z_{0,i}=\sqrt{\mu_i}f_0(\lambda_i),\qquad
 z_{j+1,i}=f_{j+1}(\lambda_i)(3-4s_j)z_{j,i}.
\end{equation}
Indeed the base case follows from the clean block. In the induction step orthogonality gives diagonality. Projecting the amplified vector onto the old successful branch gives
$3\Pi_j A_j-4\Pi_j A_j(A_j^\dagger\Pi_j A_j)$ on the input space. The new filter acts diagonally on these pairs, proving the recurrence.

\paragraph{Trying different depths with a single input.}
Try $A_0,\ldots,A_L$ in order. At each depth measure only the two outcomes $\{\Pi_j,I-\Pi_j\}$, retaining all work registers. Reading the individual flags on a failed branch could destroy coherence. On success, output the $p$ note registers and stop. On failure of an attempt, undo its circuit and test membership in the entire clean input space. If this test fails, abort the attempt sequence and output an arbitrary tuple. Otherwise continue from the recovered registers, returning an arbitrary tuple if all attempts fail. The unnormalized map for continuing is
\[
 A_j^\dagger(I-\Pi_j)A_j\ket{\mathbf m}=(1-s_j(\mathbf m))\ket{\mathbf m}.
\]
In particular a superposition can be reweighted. We account for this change explicitly. For each $\mathbf m$ the squared weight before attempt $j$ is multiplied by $w_j=\prod_{k<j}(1-s_k)^2$.

Let $b_j=\sum_{i\in G}|z_{j,i}|^2$ and $\mu_H=\sum_{i\in H}\mu_i$. We claim
\begin{equation}\label{eq:useful-mass}
                \sum_{j=0}^L w_j b_j\ \ge\
                   \tfrac1{10}\min\{1,9^L\mu_H\}.
\end{equation}
Immediately before each final filter the state on this input is normalized. Thus $s_j-b_j\le\delta_j^2$. If $\sum_{j=0}^L s_j\ge1/8$, then $w_j-w_{j+1}\le2w_js_j$ and $w_{L+1}\le e^{-1/4}$. Consequently
\[
   \sum_{j=0}^L w_j b_j
    \ge (1-e^{-1/4})/2-\sum_{j\ge0}\delta_j^2
    =(1-e^{-1/4})/2-1/768>1/10.
\]
Otherwise $\prod_{j<L}(1-s_j)\ge7/8$ and $\prod_{j<L}(1-4s_j/3)\ge5/6$. For $i\in H$ we also have $\prod_{j\le L} f_j(\lambda_i)\ge1-\sum_j\delta_j=15/16$. Equation~\eqref{eq:general-recur} gives $w_L b_L\ge(7/8\cdot5/6\cdot15/16)^2\,9^L\mu_H$, proving \eqref{eq:useful-mass}.

\paragraph{From flags to joint acceptance.}
Put $\lambda^{\mathbf m}=\prod_i\lambda_i^{m_i}$, using $0^0=1$. On the pair $(\mathbf m,i)$ the final effect $F^{\otimes p}\otimes I$ has eigenvalue $\lambda^{\mathbf m}\lambda_i$. Contributions of distinct pairs thus add in probability, including on superpositions. The success from occupation $\mathbf m$ is at least
\[
   \frac{\lambda^{\mathbf m}}{80}
     \min\!\left\{1,9^L\,\frac{r_F+m(H)}{N+c}\right\},
                \qquad m(H)=\sum_{i\in H}m_i.
\]
For the supplied copies the squared occupation coefficients have the multinomial law with $c$ trials and weights $q_i=|\langle u_i|\psi\rangle|^2$. Weighting by $\lambda^{\mathbf m}$ gives $h^c$ times the multinomial law with weights $\nu_i=q_i\lambda_i/h$. Since $\sum_{i\notin H}\nu_i\le1/(4h)$, we have $\nu(H)\ge1/4$ for $h\ge1/3$. By concavity, $\min\{1,xy\}\ge y\min\{1,x\}$ for $x\ge0$ and $0\le y\le1$. Apply this with $y=(r_F+m(H))/(r_F+c)$, whose mean under the new law is at least $1/4$. This proves the lower bound
\begin{equation}\label{eq:pre-budget}
           \frac{h^c}{320}\min\!\left\{1,9^L\,\frac{r_F+c}{N+c}\right\}.
\end{equation}

\paragraph{Query accounting.}
If $q^{\rm cost}_j$ bounds the cost of $A_j$, we may take $q^{\rm cost}_{-1}=0$ and $q^{\rm cost}_j=3q^{\rm cost}_{j-1}+4n_jv$. Summing the geometric series gives $q^{\rm cost}_j\le4992v\,3^j$. Even if every attempt is reversed, the cost is at most $14976v\,3^L$. Choose the largest affordable $L$ under this bound. Then $9^L=\Omega((1+T/v)^2)$. If even level zero is unaffordable, use $V$ alone. The same occupation calculation gives exactly
\[
       \frac{h^c}{N+c}\left(\Tr F+c\sum_i\nu_i\lambda_i\right)
           \ge \frac{h^c(r_F+c)}{4(N+c)},
\]
since $\sum_i q_i\lambda_i^2\ge h^2$. In this case $1+T/v$ is bounded by an absolute constant. Finally, $(r_F+c)/(N+c)\ge\tfrac12\min\{1,(r_F+c)/N\}$. This proves \eqref{eq:uniform-general}, also for $c=0$.

\paragraph{Average completeness.}
The same strategy runs on every setup. Since $p=c+1$, $h^c\ge h^p$, and for $\E h\ge a\ge1/2$ Jensen's inequality gives
\[
    \E\!\left[h^p\,{\bf1}_{h\ge1/3}\right]\ge a^p-3^{-p}\ge a^p/3 .
\]
On the retained instances $r_F\ge1$ follows from $h\ge1/3$. For $r>1$ the additional promise in Theorem~\ref{main:general} gives $r_F\ge r$. This proves its lower bound for fixed $v$.

\paragraph{Symmetric inputs.}
The argument before the multinomial calculation also applies to any density operator $\rho$ supported on $\mathcal S_c$. Put $u=\Tr(F^{\otimes c}\rho)$. Occupations with $m(H)<c$ contribute at most $1/4$ in total to $u$. If $u\ge1/2$ and $r_F\ge1$, the remaining occupations therefore contribute at least $u/2$ and all have $\mu_H=(r_F+c)/(N+c)$. Using \eqref{eq:useful-mass}, or $V$ alone for small budgets, gives \eqref{eq:uniform-general} with $h^c$ replaced by $u$. This also allows entanglement among the input registers.

\subsection{A matching family for every spectral count}

For $r=1$, use Theorem~\ref{th:main} and accept a successful verification with independent probability $a$. The new effect is $aP_\psi$, so all joint success probabilities are multiplied by $a^p$. We next give a construction for which there are exactly $r$ eigenvalues at least $1/4$. Only one ray is issued.

For $N\ge4$ and $r\le N/2$, split the note space into two orthogonal blocks of dimension $D=N/2$. In the first use the construction of Theorem~\ref{th:main} in dimension $D$, issuing its note $\psi$. On the second choose independently a uniform set $M_0\subseteq[D]$ of size $R=r-1$ and supply a Boolean membership query. Write $P_{M_0}$ for its coordinate projector. The combined effect is
\[
                         F=a(P_\psi\oplus P_{M_0}).
\]
The oracle has a public type bit selecting the two tables. The verifier can read the block bit, run the corresponding test and then apply the independent acceptance coin. The block bit can be retained coherently in private workspace. Both tests fit into eighteen query slots by routing unused slots to a fixed zero address. The effect has exactly $r$ eigenvalues at least $1/4$, and $h=a$ on every instance.

Remove the coin temporarily. Replace the membership oracle during the strategy by the zero function, leaving the true final test in place. By the query hybrid argument~\cite{bbbv}, the root mean square distance between the two final pure states is at most $2T\sqrt{R/D}$. Indeed, telescope on zero-function prefixes. Each such prefix is independent of $M_0$ and has expected query weight at most $R/D$ on marked positions. The squared change at one call is at most four times that weight. A final contraction, even one depending on $M_0$, cannot increase the distance.

In the modified experiment the branch with all output blocks first has mean success at most $512p(T+1)^2/D$ by Theorem~\ref{th:main}. Indeed the strategy can simulate the extra zero oracle at unchanged cost and output arbitrary first-block registers on complementary patterns. This bounds the unnormalized contribution of the all-first pattern. On each other block pattern, keep only the test on the first position in the second block. Its mean acceptance is $R/D$ times the branch weight, since that output is independent of $M_0$. The patterns are orthogonal and their weights sum to at most one. There is no factor $p$ on this term. Thus the square root of actual mean success before restoring the coin is at most
\[
 \sqrt{512}(T+1)\sqrt{p/D}+(2T+1)\sqrt{R/D}
 \le \sqrt{516}(T+1)\sqrt{(r+c)/D}.
\]
For $r>N/2$ or $N=2$, a known rank-$r$ projector containing the issued ray, scaled by $a$, suffices since $(r+c)/N\ge1/2$. Restoring the coin, the bound for every $r$ is
\begin{equation}\label{eq:general-upper}
       a^p\min\{1,1032(r+c)(T+1)^2/N\}.
\end{equation}
The setup and verifier are independent of $c,T$. This proves Theorem~\ref{main:general}. The construction realizes a prescribed spectral count. It does not prescribe the geometry of the accepted errors.

\subsection{An application to local noise}\label{sec:noise}

A noise requirement can force many large eigenvalues even when the note is entangled across all its qubits. Here noise specifies an extra requirement on the verifier. The holder still receives the original copies.

\begin{cor}[Independent depolarization]\label{cor:depol}
Let $\mathcal D_\xi(\rho)=(1-\xi)\rho+\xi I/2$ on single-qubit states, for fixed $0<\xi<1$. Suppose $\sigma=\mathcal D_\xi^{\otimes n}(P_\psi)$ satisfies $\Tr(F\sigma)\ge1/2$. For every $\beta>1$,
\begin{equation}\label{eq:noise-rank}
       r_F\ge 3^{-\beta/(\beta-1)}2^{n H_\beta(\xi/2)},\qquad
       H_\beta(x)=\frac{\log_2(x^\beta+(1-x)^\beta)}{1-\beta}.
\end{equation}
In particular $r_F\ge 2^{n H_{\rm bin}(\xi/2)-O_\xi(\sqrt n)}$, where $H_{\rm bin}$ is binary Shannon entropy. Let $r_*$ be the maximum of one and the right side of \eqref{eq:noise-rank} at $\beta=1+1/\sqrt n$. If also $h^p\ge1/2$, the holder can obtain constant joint success with
\[
      O\!\left(v\sqrt{\frac{2^n+c}{c+r_*}}\right)
\]
queries.
\end{cor}
\begin{proof}
Let $\Pi_H$ project onto the high eigenmodes. Since $F\le I/4+3\Pi_H/4$, one has $\Tr(\Pi_H\sigma)\ge1/3$. H\"older's inequality and King's multiplicativity theorem for the maximal output Schatten norm of the depolarizing channel~\cite[Theorem~3]{king} give
\[
  \tfrac13\le r_F^{1-1/\beta}(\Tr\sigma^\beta)^{1/\beta}
     \le r_F^{1-1/\beta}
          \big((1-\xi/2)^\beta+(\xi/2)^\beta\big)^{n/\beta}.
\]
The last step iterates the theorem, using the eigenvalues $1-\xi/2,\xi/2$ for one pure qubit. This gives \eqref{eq:noise-rank}. Set $\beta=1+1/\sqrt n$ and use $H_\beta(x)=H_{\rm bin}(x)+O_x(\beta-1)$ at fixed $0<x<1$. Apply \eqref{eq:uniform-general} using the resulting known lower bound on $r_F$.
\end{proof}

For polynomially many copies with $h^p\ge1/2$ and constant $v$, the resulting query exponent is at most $(1-H_{\rm bin}(\xi/2))/2+o(1)$. At large noise other arguments can give stronger bounds. For example, at $\xi=2/3$ the channel measures in a uniformly random Pauli basis and prepares the observed eigenstate, as is seen on the three Bloch coordinates. Further mixing covers $\xi>2/3$. Measuring one of $c\ge1$ inputs this way and preparing two outputs from the same classical record gives joint success at least $h^{c-1}(\Tr F\sigma)^2$ by Jensen, without any queries.

\subsection{Public error correction and the query exponent}\label{sec:code}

Yuen~\cite[Section~3.3.2]{yuen} discusses whether a public layer of error correction changes the security of an oracle scheme. We analyze the case of storage noise and ideal operations. A public encoder and decoder can be run by the holder without querying the table. The code is independent of setup. We first give an exact transfer for this architecture and then a converse that permits a general physical verifier.

\paragraph{Exact transfer.}
Let $J$ be a public isometry from $k$ logical qubits to $n$ physical qubits. Write $\mathcal E(\rho)=J\rho J^\dagger$ and let the public decoding channel $\mathcal D$ satisfy $\mathcal D\mathcal E=\id$. Issue $J\ket\psi$ and verify by decoding and applying the logical verifier. For every $c,T$ the optimal mean success is \emph{identical} to that of the logical scheme. Given a physical strategy, encode its inputs and decode its outputs in the logical game. In the other direction, decode the inputs and encode the outputs of a logical strategy. Both simulations preserve the entire joint test, including on entangled outputs. This argument only requires that the two games expose the same oracle and that the code supply no setup information.

\paragraph{Any fixed target below one.}
For the converse we strengthen the constant-success guarantee. Suppose $\E_{\rm setup}h^p=1-o(1)$. For any fixed $0<\gamma<1$, mean success at least $\gamma$ is attainable for all sufficiently large $n$ using
\begin{equation}\label{eq:high-target}
                     O_\gamma\!\left(v\sqrt{(N+c)/p}\right)
\end{equation}
queries. The same inputs must suffice throughout.

Fix a small $0<\epsilon<1/4$. In the proof of \eqref{eq:useful-mass} take high and useful cutoffs $1-\epsilon$ and $1-2\epsilon$, and place the binomial threshold midway. Choose $O_\epsilon(j+1)$ trials so the two tail errors are at most $\epsilon\,2^{-j-5}$. Take the least $L\ge0$ with $9^Lp\ge N+c$. Keep a coherent record of all decisions and unused work registers. Use a single circuit $U_*$ with a flag for any successful attempt. On success, earlier resets have returned clean work registers. Record the attempt index and route the selected outputs to common registers. Coherently skipped Boolean queries can use a $\ket+$ target. The successful columns of distinct occupations are orthogonal by \eqref{eq:general-modes} and the separate attempt labels. For any occupation with $\lambda^{\mathbf m}\ge1-\epsilon$ all its occupied modes are high. Also require that at least one high mode exists, which matters when $c=0$. Hence $\mu_H\ge p/(N+c)$ and the flag probability $s$ on this column is at least $1/10$ by \eqref{eq:useful-mass}. Its flagged mass on modes below the useful cutoff is at most $\epsilon^2/768$. Conditional on the flag, joint acceptance is at least
\[
                (1-\epsilon)(1-2\epsilon)(1-10\epsilon^2/768).
\]

Use Grover's fixed-point recursion~\cite{fixed}. Let $P_0$ be the clean input projector, $Q_*$ the final flag projector and $S_B=I+(z-1)B$ for $z=e^{i\pi/3}$. Replace $U_*$ recursively by $U_* S_{P_0}U_*^\dagger S_{Q_*}U_*$. On each input column $P_0U_*^\dagger Q_*U_*P_0$ acts by its flag probability $s$. The unflagged component is thus multiplied by $z+(z-1)^2s=z(1-s)$, and the flagged component by $z(2-s)-1$. Orthogonality persists and the failure probability is cubed. A constant number of recursions depending on $\epsilon$ reduces it below $\epsilon$ on all the indicated columns. Under setup and the original occupation weights the mean of $\lambda^{\mathbf m}$ is $\E h^c\ge\E h^p$. The mass excluded by $\lambda^{\mathbf m}<1-\epsilon$ or $h<1-\epsilon$ is $o(1)$ by Markov's inequality. The flag branch alone contributes at least $(1-o(1))(1-\epsilon)^2(1-2\epsilon)(1-10\epsilon^2/768)$. Choosing $\epsilon$ small proves \eqref{eq:high-target}.

\paragraph{Which codes are covered?}
Fix a memoryless qubit-to-qubit channel $\mathcal N$. Write $Q(\mathcal N)$ for its unassisted quantum capacity in qubits per use. In the equivalent subspace formulation~\cite{bkn,kw}, this is the supremum of $\liminf_n k_n/n$ over isometric codes with decoders satisfying
\begin{equation}\label{eq:subspace}
  \inf_{\|\phi\|=1}
   \bra\phi(\mathcal D_n\mathcal N^{\otimes n}\mathcal E_n)(P_\phi)
               \ket\phi\ \longrightarrow\ 1 .
\end{equation}
The infimum is over the entire $k_n$-qubit logical space. In the following theorem a public code satisfying \eqref{eq:subspace} contains every issued ray in its image. For the fixed sequence $p_n=c_n+1$, the physical verifier can be any public circuit of cost at most $v$ with clean $\E h^{p_n}\to1$ and mean acceptance of a single noisy honest note tending to one. The game supplies clean notes and uses independent final tests. There is no efficiency requirement on the code.

\begin{mainthm}[Storage with a public quantum code]\label{main:capacity}
For fixed $v\ge18$, $0<\gamma<1$ and $p_n=c_n+1$ with $\log_2 p_n/n\to b\ge0$, let $T_{\mathcal S,n}(\gamma)$ be the least query budget for mean joint success at least $\gamma$, setting it to infinity if the target is unattainable. Over scheme families using public codes as above,
\begin{equation}\label{eq:capacity}
  \sup_{\mathcal S}\liminf_{n\to\infty}
     \frac{\log_2(1+T_{\mathcal S,n}(\gamma))}{n}
          =\frac{\max\{Q(\mathcal N)-b,0\}}2 .
\end{equation}
In particular the optimal exponent for polynomially many copies is $Q(\mathcal N)/2$.
\end{mainthm}

\begin{proof}
Because the encoding is public, the holder can invert it on the clean inputs and run a logical strategy against $J_n^\dagger FJ_n$. Verification of this effect simply encodes and calls the physical verifier. Re-encoding the outputs preserves their joint acceptance. Therefore \eqref{eq:high-target} applies with $N=2^{k_n}$, including for a physical verifier that never decodes. The case $k_n=0$ is immediate. This bounds the exponent by $\max\{\liminf_n (k_n/n)-b,0\}/2$, proving the converse.

For achievability one can impose $\mathcal D_n\mathcal E_n=\id$ in addition to \eqref{eq:subspace} without rate loss. For the identity channel this is immediate. Otherwise choose a fixed pure qubit $\chi$ with $d=\bra\chi\mathcal N(P_\chi)\ket\chi<1$. Reserve $\ell=\lceil\sqrt n\rceil$ of the $n$ qubits for $\chi^{\otimes\ell}$, using a length $n-\ell$ code on the rest. On passing the projection onto this known product state, apply a trace-preserving extension of the inverse isometry on the data. On rejection use the noisy decoder. This is exact on clean inputs. Under memoryless noise the first branch has probability $d^\ell$, independently of the data, so the increase in worst-case error is at most $d^\ell$. The rate is unchanged.

Encode the scheme of Theorem~\ref{th:main} at logical dimension $2^{k_n}$ with these adjusted codes. Noisy acceptance follows from \eqref{eq:subspace}, and clean acceptance is one. By exact transfer and \eqref{eq:concrete}, $1+T_{\mathcal S,n}(\gamma)=\Theta_\gamma(\max\{1,\sqrt{2^{k_n}/p_n}\})$. A zero-qubit code may use a known note. Taking the supremum over achievable rates proves \eqref{eq:capacity}.
\end{proof}

The requirement \eqref{eq:subspace} is stronger than accepting a noisy banknote. Corollary~\ref{cor:depol} needs only that acceptance property and makes no assumption about a public code. Theorem~\ref{main:capacity} concerns the more restricted architecture and leaves the unrestricted noise tradeoff open.

\section{Public-key oracle money with adaptive issuance}\label{sec:bank}

Let $H\ge N$ be a power of two. Choose a uniform random function $h_0:[H]\to[H]$. Independently, for each $(a,j)\in[H]^2$ choose a fresh copy of the entire single-serial instance, including its phases, masks, independent tags and two permutations. Use one padded classical function with three types of addresses.
\begin{enumerate}
\item A key lookup on $z$ returns $h_0(z)$.
\item The verification table at $(a,j)$ returns the answers of \eqref{eq:F}, \eqref{eq:conditional} and \eqref{eq:G} for that instance.
\item A mint lookup on $(z,j,x)$ returns $s_{h_0(z),j,x}$.
\end{enumerate}
All three address types are public and admit coherent queries, including in superposition across types. The sampled function $h_0$ and the lists of row tags are available only through the specified interfaces and the issued public data and notes. No such list is supplied as free advice. The bank chooses $z_*$ uniformly, keeps it private and publishes $p_*=h_0(z_*)$. Both keys and serials have $\log_2 H$ bits, which is $n$ for $H=N$. Use the full parity encoding with padding across all three types. To issue at an allowed serial $j$ the bank prepares uniform $x$, loads $s_{p_*,j,x}$ by a word XOR at $(z_*,j,x)$, applies the phase $\zeta^{s_{p_*,j,x}}$ and clears the word by a second XOR. These honest issuance calls are outside the adversary's budget. The note consists of the classical $j$ and the $n$-qubit state. Verification uses $p_*$ and $j$ in the second interface. In this section $b$ and $m$ refer to issuance parameters, independently of the local cell and group sizes. Fix a positive integer cap $b$ on how many times a serial can be issued. The bank maintains a classical count per serial during issuance. Verification has no access to these counts.

\begin{thm}[Adaptive issuance with a per-serial cap]\label{th:public}
An adversary interleaves at most $T$ coherent public queries with $k$ adaptive classical note requests at $p_*$, $0\le k\le bH$. It chooses the serials under the cap $b$. Write $m=1+\min\{b,k\}$. The optimal probability of returning $k+1$ jointly accepted notes for $p_*$, averaged over setup and key generation, is
\[
                  \Theta\!\left(\min\left\{1,\frac{m(T+1)^2}{N}\right\}\right).
\]
More precisely, writing $P_{\rm bank}$ for this optimal probability, we have
\[
  \frac{B_N(m-1,T)}{648\pi^2}\le P_{\rm bank}
       \le \min\{1,512\,m(T+1)^2/N\}.
\]
Output serials need not be distinct. In particular $b=1$ gives order $\min\{1,(T+1)^2/N\}$ regardless of the number of requests.
\end{thm}

\begin{proof}
For the upper bound assume $m(T+1)^2\le N/512$ and put $d=\sqrt{m/N}$. Record the classical requests privately in an immutable transcript so that branches are orthogonal. Use a private validity bit to reject an invalid request, an incorrect request count or a budget violation in every hybrid. Invalid branches may be padded by identities and excluded from the accepting contraction. Group the interaction into $T$ slots, padding unused public calls by skips, with intervening issuance and free computation. Requests may depend on earlier replies.

\textit{Hiding the secret index.}
Condition on $p_*$. Draw $h'$ with each value uniform in $[H]\setminus\{p_*\}$ independently. Choose $z_*$ uniformly, include it in $Z$, and include every other input independently with probability $1/H$. Set $h_0=p_*$ on $Z$ and $h_0=h'$ elsewhere. This gives exactly the conditional law. In the auxiliary game replace $h_0$ by $h'$ in both public lookups that use it. In both games issue the requested target notes directly from the target phase lists. These preparations have identical effects to honest issuance in the real game. In the auxiliary game every prefix is independent of $Z$. For each fixed $z$, $\Pr[z\in Z]=1/H+(1-1/H)/H=2/H-1/H^2$. Thus the expected squared query mass on changed addresses is at most $2/H$ in each slot, also for a superposition of address types. At each step the difference of query actions on that mass costs at most twice its square root. Telescoping from auxiliary prefixes in the joint $L^2$ norm over setup gives an error at most $2T\sqrt{2/H}$ in the square root of success probability.

\textit{Comparing all target tables.}
Fix $h'$ and all nontarget tables. The auxiliary mint lookup now depends only on these fixed data. Fix the target phases, masks and tags. Apply \eqref{eq:transfer} jointly over all target serials, comparing the matching shuffles conditional on all row permutations, and only then replacing the row permutations. This uses the tensor product of the contractions of Lemma~\ref{lem:balance} and the indexed comparisons of Section~\ref{sec:records}. The total error in the square root of success is at most $2.7T/\sqrt N$ independently of $H$. Use a fresh private conditional register in each slot and ignore it at acceptance. Issuance and the ideal tests do not access the permutations. Average the remaining setup data in $L^2$.

\textit{A product of good subspaces.}
Purify the target phases, masks and tags. Write $\sigma$ for the immutable classical request transcript, $c_j(\sigma)$ for the number of notes issued at serial $j$, and $P_{j,c}$ for the projector of Section~\ref{sec:good} at serial $j$ with input count $c$. On valid branches use the projector
\[
  P_{\rm tr}
  =\sum_{\sigma\ {\rm valid}}\ket{\sigma}\bra{\sigma}
                    \otimes\bigotimes_{j\in[H]} P_{j,c_j(\sigma)} .
\]
Rejected branches are discarded by the accepting contraction. Equivalently we track only the subnormalized state on valid prefixes, for which discarding an invalid request is contractive. Free operations on the adversary's registers commute with $P_{\rm tr}$.

At a valid request for $j$, the issuance isometry $\mathcal I_j$ extends the transcript, appends $N^{-1/2}\sum_x\ket x$ and adds $e_x$ to $S_j$ in superposition. Writing $c_j=c_j(\sigma)$, for each allowed tuple of charged bins we have
\[
 S_j+\sum_C A_C e_{x_C}\in\mathcal M_{c_j}
 \ \Longrightarrow\
 S_j+e_x+\sum_C A_C e_{x_C}\in\mathcal M_{c_j+1}.
\]
The local root projections are unchanged, so $(I-P_{\rm tr}^{\rm new})\mathcal I_j P_{\rm tr}^{\rm old}=0$ on each valid request branch. This remains true if the serial has already been queried coherently. Recording a classical choice in the transcript makes distinct requests orthogonal. Consequently issuance cannot increase the norm of the bad component.

Issuance leaves $D_j,R_j$ and the slots unchanged, so Section~\ref{sec:budget} applies separately to each serial with the total budget $T$. A public call at a fixed target serial acts trivially on the other records. Their projectors act on auxiliary factors and preserve the local cutoffs. We can thus bound the leakage of this call by the single-serial estimates with $c_j+1\le m$. Calls to nontarget data do not touch the target records. The address type and query serial remain orthogonal controls. Summing squared bounds over these controls and the transcript yields the recurrence of \eqref{eq:leak}, with final bad amplitude at most $16.2Td$ independently of $k,H$.

\textit{Selecting the final test.}
Measure the output serials and keep a private copy. On every valid branch choose the least serial $j$ that occurs at least $c_j+1$ times. Such a serial exists since the number of outputs is $k+1$ and $\sum_j c_j=k$. Keep its first $c_j+1$ occurrences and drop the other tests. This can only increase success. Both choices depend solely on the classical output record and transcript. Their branch projections commute with $P_{\rm tr}$. Lemma~\ref{lem:terminal} at the selected serial bounds the good contribution by $2\sqrt{m/N}$ times the branch norm, with all other hidden registers treated as auxiliary. Summing squares over the orthogonal branches introduces no multiplicity factor. Adding the bad amplitude and restoring the comparisons gives
\[
 \sqrt{P_{\rm real}}\le 2d+16.2Td+2.7T/\sqrt N+2T\sqrt{2/H}
                    \le22(T+1)d.
\]
Squaring gives coefficient $484$ in the assumed range. Outside it probability one suffices for coefficient $512$. To attain the order, request $m-1$ copies of one serial and distribute the remaining requests among the others within the cap. Keep the latter notes untouched and apply Theorem~\ref{th:limit} to the selected serial, choosing any fixed serial when $k=0$. The lower constant follows as in Theorem~\ref{th:main}.
\end{proof}

\paragraph{Why the row tags cannot be free public data.}
Consider the modified experiment in which the entire list $(\tau_z)_z$ for one target serial is available for free. Its values can then be used in coherent lookup gates at no query cost. Already with $k=0$, the following procedure produces a note using $O(N^{1/3})$ Boolean queries with probability $1-O(N^{-1/3})$. This contradicts the $O(N^{-1/3})$ upper bound that Theorem~\ref{th:public} would give at that budget if it extended to this modified experiment.

Fix any instance. For a logical label $x$ choose $h\in H_x$ and $1\le y\le L$. Query $F(h)$, then $G(z,y)=((w,y'),\beta)$ and $C(w,\tau_w)$ using the extra list. These three words determine $v=a(h_w)$ and
\[
           \delta=\beta-y'\tau_w+y\tau_z-f_w+f_z=s_v-s_x .
\]
Among the $KL$ choices of $(h,y)$, exactly $KL/N$ lead to each $v$ by \eqref{eq:balanced}. Take $r=\lceil N^{1/3}\rceil$ independent uniform samples at $x=0$. Abort on a repeated destination, which has probability at most $r(r-1)/(2N)$. Otherwise store the set $S$ of destinations and $D_v=s_v-s_0$ for $v\in S$.

Now work in uniform superposition over $x$. For every $x$ and every such $S$ the marked fraction of pairs with $v\in S$ is exactly $r/N$. Use the attenuation of Section~\ref{sec:limit} to search exactly, with $j=\lceil\pi/(4\arcsin\sqrt{r/N})-1/2\rceil$ iterations. Compute the marked edge data and apply $\zeta^{D_v-\delta}=\zeta^{s_x-s_0}$. This phase is constant on all marked work states for the same $x$. Undo the edge data and the search, leaving the desired note up to a global phase. Each predicate costs at most six Boolean calls including erasure, so $3r+12j+6$ calls suffice in the worst case. This argument uses the extra list precisely at the conditional lookup of the destination row.

\section{Discussion}\label{sec:discussion}

For the phase states in \eqref{eq:note}, conjugate access changes the query cost by a factor asymptotic to $\sqrt{c+1}$ when $c=o(N)$ and the target success is fixed. Corollary~\ref{cor:interfaces} shows that exposing the full table can preserve the resulting order. The constants in \eqref{eq:concrete} are sufficient bounds. Determining the leading constant for Boolean queries remains open. The exact finite-budget formula of Theorem~\ref{th:haar} applies to the Haar ensemble.

The tables have exponential size in $n$. The proof uses both the prescribed counts and the independent randomness inside the tables. It gives no efficient standard-model implementation. The spectral-count construction in Section~\ref{sec:general} does not guarantee tolerance to a specified noise channel. Theorems~\ref{th:main} and~\ref{th:public} concern one additional note and average over setup for each fixed strategy. Advice depending on the sampled table could change the problem even without queries.

Can a table of $O(N^2)$ words suffice? Appendix~\ref{sec:entropy} distinguishes entropy from table size and identifies two obstacles to shrinking the present construction while preserving the same local proof. Theorem~\ref{main:general} settles the dependence on copies for general verification with independent output tests. At small fixed noise $0<\xi<1/3$, how close can a construction come to the exponent in Corollary~\ref{cor:depol} without a public code for the whole logical space? A second question is how the law changes when the issuer supplies independent mixed states whose joint support need not be symmetric.

\clearpage\appendix

\section{Hidden randomness and the size of the matching}\label{sec:entropy}

\subsection{How much hidden randomness is necessary?}

This section treats the single-serial model with common fixed public data. The number of secret bits needed to select an instance can be much smaller than the size of the table accessed by public queries. All logarithms in information quantities are base two.

\begin{thm}[Support and entropy]\label{th:entropy}
The distribution in Theorem~\ref{th:main} can be replaced by a public list indexed by a uniform secret string of $O(N)$ bits, preserving its asymptotic bounds simultaneously for all $c,T$. Conversely, consider any family of discrete distributions of pure rays with optimal zero-query success at most $C_0\min\{1,(c+1)/N\}$ for a constant $C_0$ independent of both $N$ and $c$. The Shannon entropy of the ray is $\Omega(N)$, so its support has size at least $2^{\Omega(N)}$.
\end{thm}
\begin{proof}
\textit{Sufficiency.}
It suffices to handle $T\le\lfloor\sqrt N\rfloor$ and $p\le N$. The larger budgets or copy counts have the trivial upper bound up to constants. Expand the joint probability for any fixed algorithm in the computational basis. The only instance-dependent factors on a ket path are the input phases, at most $T$ Boolean answer indicators, and the final conjugate phases from the accepting bras. Multiply by a conjugate path. Every term is a constant times a product of at most $2\lfloor\sqrt N\rfloor$ answer indicators and a character
$\zeta^{(m-m')\cdot s}$ with both integer histograms of mass at most $2N$. The address set has size $N^{O(1)}$. Including repetitions there are at most $N^{O(\sqrt N)}$ indicator products, and at most $\binom{3N}{N}^2$ character choices by counting weak compositions.

Put the real and imaginary parts of these products into a vector for each instance, of dimension $2^{O(N)}$. Carath\'eodory's theorem gives a convex combination of at most one plus that dimension many instances with the same expectation vector. Hence it preserves the expected probability for every strategy simultaneously, even a strategy designed after seeing this list and its weights. If there are $L$ instances, round the weights to multiples of $1/D$ for the smallest power of two $D\ge LN$, distributing the rounding remainder so each error is at most $1/D$. Total variation is at most $1/N$, absorbed by the upper bound. The universal lower bound holds pointwise. The resulting list allows repeated entries and requires $\log D=O(N)$ bits. This is a nonuniform existence proof.

\textit{Necessity via recovery.}
Let $X$ be the random ray itself, with pure-state projectors $P_x$. We may assume $H_{\rm Sh}(X)<\infty$, as otherwise the entropy and support conclusions are immediate. Put $\rho_j=\E_X P_X^{\otimes j}$ with $\rho_0=1$, and let $p_j$ denote the optimal zero-query joint success for $j$ input copies and $j+1$ outputs. For every integer $m\ge1$,
\begin{equation}\label{eq:entropysum}
       H_{\rm Sh}(X)\ \ge\ S(\rho_m)\
                 \ge\ \sum_{j=0}^{m-1}\log_2(1/p_j),
\end{equation}
where $S$ is von Neumann entropy. The first inequality is the entropy bound for a mixture of pure states. We prove the second by recovering one extra copy. For related uses of recovery in cloning see Marvian and Lloyd~\cite[Section~V.B]{ml}.

Consider the classical label $X$, the first $j$ copies $B$ and one further copy $C$. Conditional on $X$ the states of $B$ and $BC$ are pure, so
\[
          I(X:C\mid B)=S(\rho_{j+1})-S(\rho_j).
\]
By the recovery theorem of Fawzi and Renner~\cite[Theorem~5.1]{fr} there exists a channel $\mathcal R_j:B\to BC$ whose recovered state, including the untouched label, has root fidelity at least $2^{-I(X:C\mid B)/2}$ with the original state. This theorem allows countable labels. The channel depends on the ensemble and $j$, and is fixed before $X$ is drawn. It is therefore a zero-query strategy in our model, including when $j=0$.

Set $a_x=\Tr(P_x^{\otimes(j+1)}\mathcal R_j(P_x^{\otimes j}))$. By the block structure in $X$ and conditional purity, the root fidelity is $\E_X\sqrt{a_X}$. Consequently
\[
   p_j\ge\E_X a_X\ge(\E_X\sqrt{a_X})^2
                 \ge 2^{-\left(S(\rho_{j+1})-S(\rho_j)\right)}.
\]
Taking logarithms and summing proves \eqref{eq:entropysum}. Choose $m=\lfloor N/(2C_0)\rfloor$, where $C_0\ge1$ is a uniform constant satisfying $p_j\le C_0(j+1)/N$. Every summand is at least one bit. Thus $H_{\rm Sh}(X)=\Omega(N)$, and the support bound follows from the maximum entropy of a distribution on a finite set.

\end{proof}

The statement concerns a distribution hidden behind query access. The descriptions of all candidate tables may be public. Neither the list size nor the time to implement the free operations is required to be polynomial in $n$.

\subsection{A lower bound for the fixed-count comparison}\label{sec:couplinglimit}

We explain why replacing the contraction in Section~\ref{sec:balance} by conditional expectation on two actual permutations would be costly. The map $QK\mathcal I$ there acts on compressed memories and is outside this argument. Here $U$ may vary. This statement concerns a proof method. It puts no general space bound on quantum money. A different comparison, even for this family, might avoid the cost.

\begin{prop}[Cost of comparing by a coupling]\label{prop:couplinglimit}
Fix $\pi,g,s,\tau$ of Section~\ref{sec:construction}. Suppose each of $N$ ordinary groups on each side has $U/(2N)\le m\le U/N$ ports and $\mu=m^2/U\ge1$. Couple a uniform permutation of the $U$ ports to any distribution in which each ordinary cell has fixed count $C$. For its single address-independent conditional expectation $\Gamma$ and the full parity query operators $O,O'$ on the two actual matching tables,
\[
             \norm{\Gamma O-O'\Gamma}_{\op}\ \ge\ \frac{N}{528\sqrt U}.
\]
Consequently a bound $O(1/\sqrt N)$ on this norm requires $U=\Omega(N^3)$. The conclusion applies even if we test only left addresses.
\end{prop}
\begin{proof}
On the normalized $L^2$ spaces of the two permutation laws, write $\Gamma f=\E[f(\Pi)\mid\Pi']$ where $\Pi'$ has fixed counts. Use a constant vector-valued function $f$ with normalized uniform superpositions of the left address and parity mask, and target $(\ket0-\ket1)/\sqrt2$. Since $\Gamma f=f$, taking the inner product of $(O'\Gamma-\Gamma O)f$ with the unit vector $O'f$ gives the average fraction of changed left addresses. Indeed averaging the phase product over masks gives one for equal words and zero for unequal words. With the rows and phases fixed, equality of words is exactly equality of mates.

Each changed address contributes at most two to the sum of absolute count differences. For a single ordinary count $X$ in the unrestricted matching the norm is therefore at least $N^2\E|X-C|/(2U)$. Write $Y=X-\mu$. The hypergeometric variance is $\mu(1-m/U)^2U/(U-1)\ge\mu/4$. For sampling without replacement the elementary symmetric mean inequality bounds $\E e^{tX}$ by $(1+(m/U)(e^t-1))^m$. Thus $\E e^{tY}\le e^{\mu(e^t-1-t)}\le e$ at $t=\pm1/\sqrt\mu$, since $e^t-1-t\le t^2$ for $|t|\le1$. Expanding $\cosh(Y/\sqrt\mu)$ gives $\E Y^4\le24e\mu^2$. By the triangle inequality, Jensen and H\"older,
\[
 \E|X-C|\ge\tfrac12\E|Y|
       \ge\frac{(\E Y^2)^{3/2}}{2(\E Y^4)^{1/2}}
       \ge\frac{\sqrt\mu}{132}.
\]
Now $\sqrt\mu=m/\sqrt U\ge\sqrt U/(2N)$ gives the claim.
\end{proof}

\subsection{A charged merger on a reachable prefix}\label{sec:merge-limit}

There is a second cost in the unrestricted experiment, independent of the comparison of cell counts. We allow the number $M$ of rows to vary with equal nonempty bins, keeping $L$ ports per side at each row and $U=ML$. We use the full parity interface and the histogram projector $P$.

\begin{prop}[Cost of merging two charged rows]\label{prop:merge-limit}
Let $c=0$, $M\ge N$ and $2\le k\le N$. There is an exact compressed prefix $\xi$ of $2k$ Boolean queries for which the first compression $C_u$ of the next $G$ query satisfies
\[
       \norm{(I-P)C_uP\xi}
          \ \ge\ \sqrt{(k-1)/M}\,\bigl(1-2\sqrt{2k/M}\bigr).
\]
The same lower bound times $1-1/U$ holds for the first modular load of that $G$ query with a clean answer, in the expansion of Section~\ref{sec:schedule}.
\end{prop}

\begin{proof}
Choose $h_i$ in distinct bins $x_i$ for $1\le i\le k$. For each $i$, load $F(h_i)$ by one Boolean query, copy the row into a fresh register $a_i$, apply the phase given by the last field and unload by a second query. In each lookup skip the conditional XORs. With a $\ket-$ parity target, Hadamards on the mask before and after the query implement word XOR. By Section~\ref{sec:schedule}, this acts as $C_{h_i}X^{\rm xor}_{F(h_i)}C_{h_i}$, with the XOR controlled by the stored entry and acting trivially on absence. The two inner compressions of the load and unload commute through the accessible gates and cancel. Thus the pair acts as $C_{h_i}$, followed by copying the row and applying the mask update with frequency one on a hit, followed by $C_{h_i}$ again. The tag field has frequency zero throughout the resulting response.

Let $\chi$ be the normalized uniform superposition over distinct row tuples $r=(r_i)$ with $a=r$, raw inverse entries $h_i$ at $r_i$, all other entries blank, all auxiliary modes zero, empty outer record and
\[
                   R=\sum_i e_{r_i},\qquad S=-\sum_i e_{x_i}.
\]
A final record of size $k$ requires an insertion at each step, with a unique history for each such tuple. With $d=M-i+1$ choices at step $i$, the insertion amplitude is $1/\sqrt d$. Once the row is copied, the last compression keeps that same entry with diagonal coefficient $1-1/d$. Hence
$\ip{\chi}{\xi}=\prod_{i=1}^k(1-1/(M-i+1))=1-k/M$.
Replacing each transformed hit $A\ket{h_i}$ in $\chi$ by $\ket{h_i}$ gives a good vector of overlap $(1-1/M)^k$ with $\chi$. Let $J$ select distinct $a_i$ and the displayed records $R,S$ with $r=a$, without testing the slots. The triangle inequality gives $\norm{JP\xi}\ge1-2\sqrt{2k/M}$.

Query a left port at row $a_1$. The first compression extends uniformly. For any mate at $a_i$, $i>1$, the new tree has charge two and the remaining $k-2$ charged singletons have charge one. Their total contribution has support at most $k-1$, while the required $\sum_i e_{x_i}$ has support $k$ over the field. The good space is zero there. The controls $a,R,S$ separate these branches from all other inputs. Their fraction $(k-1)L/U$ proves the first claim.

For the first modular load retain only extensions whose stored mate equals the mate in the answer. This keeps the diagonal coefficient $1-1/U$ of the final compression. Given the mate and phase frequency, the mask shift is injective and preserves the merged charge. The same orthogonal branches therefore give the second claim.
\end{proof}

Taking $k$ a small constant times $\sqrt N$ shows that uniform $O(1/\sqrt N)$ leakage on these projected prefixes requires $M=\Omega(N^{3/2})$. The example has only one edge. This limits the one-step proof even if cycles are allowed, and gives no lower bound on the size of a secure oracle.

\subsection{A tag-size constraint for the same invariant}\label{sec:tag-limit}

The next example concerns a uniform operator bound on sparse good inputs, a stronger requirement than an estimate just on reachable prefixes. It applies to the reduced conditional inverse query of Lemma~\ref{lem:password}.

\begin{prop}[Leakage from a neutral edge]\label{prop:tag-limit}
Assume the port sets admit an edge between distinct rows, as in Section~\ref{sec:construction}. There exists a good input with one stored edge and only one occupied row on which one compressed $C_0$ XOR leaks exactly $2\sqrt{q-1}/q$ in norm.
\end{prop}
\begin{proof}
Set $c=0$, $R=S=0$, and use a single edge between distinct rows $z$ and $w$. Both prescribed modes are $\omega_0$. Take every position factor blank and every tag uniform except at $w$, where its tag has a nonzero Fourier mode. This is good by choosing $w$ as root. Query $(z,t)$ with the marker target in $\ket-$, and the position answer uniform over all padded binary strings. There are no occupied raw positions. The first inverse compression therefore supplies the full uniform position at $z$. The response phases by $-1$ exactly at tag $t$, independently of the position, so the second compression returns the position to blank exactly.

The overlap of the resulting tag at $z$ with the uniform tag is $1-2/q$. The entire perpendicular component is outside the neutral subspace since $w$ already has a perpendicular deviation. Its norm is $\sqrt{1-(1-2/q)^2}$, giving the result.
\end{proof}

The same input on the hidden registers also exhibits leakage for an answer initialized to $\ket{0,0}$. Since the deviation at $w$ remains, good projection requires the joint blank $\omega_0$ at $z$. Pulling that bra through the last compression gives a uniform position and tag at the response. The surviving answer vector is
\[
 \left(1-\frac1q\right)\ket{0,0}+\frac1{Mq}\sum_{h\in\mathcal D}\ket{h,1}.
\]
Thus the squared leakage is $2/q-(1+1/M)/q^2$. This computation concerns the same sparse input and makes no claim that an actual prefix reaches it.

For this architecture, a uniform $O(1/\sqrt N)$ one-step estimate at $c=0$ for both operations in Propositions~\ref{prop:merge-limit} and~\ref{prop:tag-limit} forces $M=\Omega(N^{3/2})$ and $q=\Omega(N)$. Their product is the number of conditional addresses. Thus the $N^{5/2}$ exponent is tight for these two proof requirements together. This does not rule out a stronger invariant, an analysis averaged over the relevant inputs, a proof over several steps, or a different oracle.

\section{Why the conditional register is retained}\label{sec:residue}

\paragraph{Across the middle gate.}
In the simulation of Section~\ref{sec:schedule}, the last $C_0$ XOR need not clear the position and marker in the compressed experiment, even when they started at zero. Here is an exact example for any row size $M\ge2$ in the algebra of partial injections. Set every tag and every $s_x$ to zero, and $g_z=\mathbf 1_{z=1}$. Use row zero, the correct tag, and phase kickback for the low bit of $f$ only. The true answer is always zero. In the compressed calculation the probability that the position or marker is nonzero at the end is
\[
 4x(1-x),\qquad x=M^{-2}+M^{-4}.
\]
This is a property of the simulated workspace. It makes no change to real verification. For example, at $M=3$ the probability is $2840/6561$. This small size illustrates the algebra alone.

\paragraph{Calculation.}
Write $a_h$ for the one-edge record $h\mapsto0$, $b_h$ for $h\mapsto1$, and $A_0=M^{-1/2}\sum_h\ket{a_h}$. Let $C^{\rm inv}$ denote compression at row zero, so it exchanges $\ket\varnothing$ and $A_0$. After the first $C_0$ load, each hit branch $h$ has weight $1/M$ and normalized record
\[
 \chi_h=C^{\rm inv}\ket{a_h}=\ket{a_h}
           +(\ket\varnothing-A_0)/\sqrt M .
\]
Let $C_h$ compress at position $h$ and $P_1$ test for a stored $h\mapsto1$. Applying the base-extension rule to these three terms gives
\[
 P_1 C_h\chi_h=\frac{1}{M^2}\ket{b_h}
  -\frac{1}{M\sqrt{M-1}}\sum_{k\ne h}\ket{a_k,b_h}.
\]
Its squared norm is $x$. The middle parity is $C_h(I-2P_1)C_h$. Just before the last controlled XOR the branch record is therefore $C^{\rm inv}C_h(I-2P_1)C_h\chi_h$. Every edge in its support touches position $h$ or row zero. By injectivity the only such record containing $a_h$ is the singleton $a_h$ itself. Its amplitude is $1-2x$. These clean records are orthogonal for distinct $h$, and the last compression preserves their joint norm. The complement has probability $1-(1-2x)^2=4x(1-x)$.

\paragraph{Consequence for the proof.}
A fresh private register per slot gives the same input-output channel in the real computation. The comparison estimates refer to the full state with these registers retained, so there is no need to add a failure probability for this residual event. Projecting these registers onto zero in the compressed calculation would change the experiment being bounded.

\section{Principal angles for a fixed set of allowed bins}\label{sec:angles}

This calculation refines the priority comparison of Lemma~\ref{lem:reorder} for one tree. Fix one charged tree and a nonempty set $F$ of allowed bins for it, before projecting the remaining components. Put $\lambda=|F|/N$. At a vertex, for any sum $E$ of incident pin projections and bin projector $P_F$,
\[
 E P_F E=\lambda E .
\]
Indeed all pins have the same uniform position factor and mutually orthogonal tag modes. In particular the norm for all those directions together is $\sqrt\lambda$ if $E\ne0$.

Let $J_u$ embed a free slot at $u$ with every other vertex pinned toward $u$. If $u,v$ are adjacent, their images meet in the common edge vector $\chi_e=J_u\omega_{u,v}=J_v\omega_{v,u}$, where $\omega_{u,v}=\omega_{w_{u,e}}$ is the pin at $u$ toward $v$. The cross Gram operator is $\ket{\omega_{u,v}}\bra{\omega_{v,u}}$. Nonadjacent distinct roots have orthogonal images by an internal path vertex. Distinct edge vectors are orthogonal. Each priority order assigns the shared direction to the higher endpoint.

For $0<\lambda<1$, write
\[
 J_u P_F\omega_{u,v}/\sqrt\lambda
    =\sqrt\lambda\,\chi_e+\sqrt{1-\lambda}\,a_{u,e}.
\]
The residuals $a_{u,e}$ are orthonormal over incidences and perpendicular to all edge lines by the two Gram identities above. Indeed $\langle\omega_{u,v},P_F\omega_{u,w}\rangle=\lambda\mathbf 1_{v=w}$, and distinct root images can pair only through their common edge line. Subtracting the shared line therefore leaves zero cross terms. The remaining allowed vectors at each root, perpendicular to the restricted pins, have the same images in both orders.

\paragraph{Exact principal angles.}
In the orthogonal three-space spanned by $\chi_e,a_{u,e},a_{v,e}$, the allowed plane when $u$ wins has unit normal $\sqrt{1-\lambda}\,\chi_e-\sqrt\lambda\,a_{u,e}$. In fact the winning endpoint contributes $\sqrt\lambda\,\chi_e+\sqrt{1-\lambda}\,a_{u,e}$ and the losing endpoint contributes $\sqrt{1-\lambda}\,a_{v,e}$. The analogous normal when $v$ wins has inner product $1-\lambda$ with it. Thus every reversed edge contributes exactly one nonzero principal sine
\[
                         \sqrt{2\lambda-\lambda^2}.
\]
For a full fiber both ranges are equal, since all residual vertex directions and all edge lines are available. The empty fiber has zero range. The principal sine above applies to a fixed nonempty proper fiber before coupling to other components. In the proof of Lemma~\ref{lem:reorder} we sum over orthogonal coefficient fibers before applying the common synthesis for the remaining components.

\end{document}